\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\input{glyphtounicode}
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.90]{helvet}

\usepackage{microtype,enumitem,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{titlesec,booktabs,tabularx}
\usepackage{needspace}
\definecolor{ink}{HTML}{17324A}
\definecolor{sea}{HTML}{006F70}
\definecolor{pale}{HTML}{E3F2F0}
\definecolor{shade}{HTML}{EDF1F6}
\definecolor{note}{HTML}{536572}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
  unicode=true,bookmarksnumbered=true,bookmarksopen=false,
  pdfauthor={Runtao Xie},pdftitle={The Tight Adaptivity Gap of the Asymmetric A Priori TSP},
  pdfkeywords={a priori TSP, directed metrics, adaptivity gap, independent activation, Lean 4},
  pdfsubject={Independent vertex activation in directed metrics}]{hyperref}
\usepackage[font=small,labelfont={sf,bf,color=ink}]{caption}
\title{The Tight Adaptivity Gap of the Asymmetric A Priori TSP}
\author{Runtao Xie}
\date{}
\newcommand{\affiliation}{School of Mathematics and Statistics, Yunnan University}
\newcommand{\authoremail}{\href{mailto:xieruntao7@163.com}{\texttt{xieruntao7@163.com}}}

\newcommand{\proofrepo}{https://github.com/taozi7/directed-a-priori-tsp}
\newcommand{\proofrevision}{86dc503731b3847cc1528295d54834d788871a5a}
\newcommand{\proofblob}{\proofrepo/blob/\proofrevision}
\newcommand{\decl}[3]{\href{\proofblob/Gap/#1.lean\#L#2}{\textcolor{note}{#3}}}
\newcommand{\modulefile}[1]{\href{\proofblob/Gap/#1.lean}{#1}}
\newcommand{\prooflink}[2]{\href{\proofblob/#1}{\texttt{#2}}}
\newcommand{\fixedrevision}{\href{\proofrepo/tree/\proofrevision}{\texttt{86dc503}}}

\titleformat{\section}{\Large\sffamily\bfseries\color{ink}}{\thesection}{.7em}{}
\titleformat{\subsection}{\large\sffamily\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.7ex plus 1ex minus .3ex}{1.2ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus 1ex minus .3ex}{.8ex}
\setlist[enumerate]{leftmargin=*,itemsep=.3em,topsep=.5em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\AG}{\operatorname{AG}}
\newcommand{\opt}{\operatorname{tsp}}
\newcommand{\reach}{\rightsquigarrow}
\newcommand{\cellset}{\mathcal{C}}
\newcommand{\doi}[1]{\mbox{DOI~\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\newcommand{\secref}[1]{Section~\ref{#1}}
\newcommand{\lemref}[1]{Lemma~\ref{#1}}
\newcommand{\thmref}[1]{Theorem~\ref{#1}}
\newcommand{\propref}[1]{Proposition~\ref{#1}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\lean}[1]{\par\nobreak\smallskip\noindent
  {\color{note}\footnotesize\sffamily\textbf{Lean}\enspace
   \ttfamily\raggedright #1\par}\smallskip}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\maketitle}{%
  \begingroup
  \setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  \raggedright
  {\LARGE\sffamily\bfseries\color{ink}\rightskip=.40\linewidth plus 1fil
   \hyphenpenalty=10000\@title\par}
  \vspace{.75em}
  {\large\bfseries\@author\par}
  \vspace{.14em}
  {\small\affiliation\hfill\authoremail\par}
  \vspace{.65em}
  {\color{sea}\hrule height .65pt}
  \endgroup}
\makeatother
\begin{document}
\thispagestyle{plain}
\maketitle
\begin{abstract}
In the asymmetric a priori traveling salesman problem, we fix a cyclic
order before learning which vertices are active and then visit the
active vertices in that order. The adaptivity gap is the worst-case
ratio of the minimum expected cost of a fixed order to the expected
cost of a tour optimized after activation. We prove that for independent
activations on $n$ vertices this gap is $\Theta((n/\log n)^{1/3})$.
The lower bound holds even when all activation probabilities are equal.
It follows from a cyclic grid whose dimensions balance the mean load
of a column against the maximum load over all columns. For the upper
bound, we construct a fixed order in batches using a sampled reference
tour. A uniform occupancy estimate controls paths chosen after sampling,
and a permutation argument restores their prescribed exits. A Lean 4
formalization establishes the finite inequalities behind both bounds.
\end{abstract}

\section{Introduction}\label{sec:intro}
A fixed customer order simplifies repeated routing. On a one-way road
network, two customers who are individually inexpensive to insert
may be costly to visit together. How much does committing to an
order cost when demand is independent?

Let $V$ have $n$ vertices and let $d:V\times V\to[0,\infty)$ satisfy
$d(v,v)=0$ and the directed triangle inequality
$d(u,w)\le d(u,v)+d(v,w)$. We allow zero distances between distinct
vertices. Include each $v$ in $A$ independently with probability $p_v$.
For a cyclic order $T$ write $T[A]$ for its restriction to $A$ and $d(T[A])$
for the sum of its successive arc lengths, including the closing arc.
Write $\opt(A)$ for the minimum of this sum over orders of $A$.
An empty or singleton tour has cost zero. For an instance $I=(V,d,p)$ put
\[
 P(I)=\min_T \E\,d(T[A]),\qquad B(I)=\E\,\opt(A),\qquad
 \AG(n)=\sup_{\substack{|V|=n\\ B(I)>0}}\frac{P(I)}{B(I)}.
\]

Write $\AG_{\rm eq}(n)$ for the same supremum under the additional
constraint $p_v=p_w$ for every $v,w\in V$. All probabilities belong
to $[0,1]$. In particular every expectation above is a finite sum,
with weight $\prod_{v\in U}p_v\prod_{v\notin U}(1-p_v)$ for $A=U$.

\begin{theorem}[Finite bounds and asymptotic order]\label{thm:main}
Put $L=\floor{\log_2 n}$ and
\[
 A_0=2600\cdot10^8\cdot40000+307212,\qquad
 c=\frac{1}{2\cdot16384^3},\qquad C=8(6A_0)^3 .
\]
For every integer $n\ge 2^{819200}$,
\begin{equation}\label{eq:main}
  cn\le L\AG_{\rm eq}(n)^3\le L\AG(n)^3\le Cn.
\end{equation}
Consequently both gaps have order $\Theta((n/\log n)^{1/3})$.
\end{theorem}
\lean{\decl{Extraction}{93}{finite\_bounds},
  \decl{Extraction}{77}{adaptivity\_gap},
  \decl{Extraction}{84}{upper\_all}}

The grid construction gives the lower bound for $n\ge16384$.
The threshold in \thmref{thm:main} comes from the upper bound.
A separate Lean proof extends \eqref{eq:main} to every $n\ge2$
with the same constants, as explained in \secref{sec:discussion}.

In \secref{sec:batch} we reduce the per-instance upper bound to a
batch lemma. Sections~\ref{sec:windows}--\ref{sec:assembly} prove that
lemma, and \secref{sec:suprema} passes to the two suprema.

Randomizing the a priori order independently of $A$ gives a convex
combination of fixed-order costs and cannot improve $P$. Our upper
bound is existential and uses optimal tours of auxiliary samples.
The proof makes no running-time claim.

\subsection{Context and proof strategy}
Jaillet~\cite{Jaillet} studied a priori tours for probabilistic traveling
salesman problems. In the symmetric independent model, the work of
Shmoys and Talwar~\cite{ST} gives a constant upper bound on the gap.
Blauth, Neuwohner, Puhlmann, and Vygen~\cite{BNPV} obtained improved
approximation guarantees relative to the optimum a priori tour.
For the asymmetric model, Christalla, Puhlmann, and
Traub~\cite[Theorems 1.1--1.3]{CPT} proved a lower bound of
$\Omega(n^{1/4}/\log n)$ and an upper bound of $O(\sqrt n)$ on $\AG(n)$.
They also gave a randomized $O(\log^8 n)$ approximation to $P$ in
quasi-polynomial time. Such a guarantee is compatible with a larger
adaptivity gap because the algorithm is compared with $P$ and the gap
itself compares $P$ with $B$.

The lower bound in \secref{sec:grid} balances the mean load of each column
against the maximum over all columns. For the upper bound, a useful
intermediate problem is to serve many potential customers at constant
expected cost after rescaling $B$ to one. Consider customers of activation probability
about $1/k$, of total activation mass $M$. A reference sample has about $M$
customers. We seek a fixed list of order $Mg$ customers for a suitable
integer $g$. A group of $g$ customers costs little to serve if each customer
can replace a short interval and the cost of moving between two group
members is small. Only the second and subsequent active group members incur
the latter cost. If that cost is at most $D$, the expected total charge for
$O(M)$ groups is $O(Mg^2D/k^2)$. To see where the exponent $1/3$
comes from, take $g$ to be a fixed constant greater than one and use
$M\le n/k$.
The upper estimate for the charge at $D$ of order $1/\log n$ becomes
$O(n/(k^3\log n))$. It is bounded at $k=(n/\log n)^{1/3}$. Beyond
this threshold we can increase $g$ and thereby save batches.

The proof uses $D$ proportional to $\log(2g)/\log n$. When such groups are
scarce, we exploit the small number of paths that can interact locally.
We show that either the paths can cover many more customers than were
sampled or the sample satisfies many unlikely occupancy constraints. These
paths may permute their exits. We restore the original exits before turning
the paths into an order. This step permits the cost of a detour to be
charged only when it serves an active customer.

\paragraph{Reading the proof.}
Each name on a line marked \textsf{Lean} links to the corresponding
declaration in the \href{\proofrepo/tree/\proofrevision}{Lean~4 source}
at revision \fixedrevision. We omit the common namespace \texttt{Gap}.
Some links identify a definition or an intermediate estimate used in
the argument. \secref{sec:discussion} describes the scope of the
verification and gives a guide to the source files.

\section{A lower bound with identical probabilities}\label{sec:grid}

We use the cyclic grid of Christalla, Puhlmann, and Traub
\cite[Section~3]{CPT} with a different aspect ratio.
The number of columns sets the price of returning to a column.
The largest number of active customers in any column controls how many
turns an adaptive tour needs. We choose the two dimensions so that the
mean column load is logarithmic. We will see that the expected maximum
load has the same order of magnitude.

\subsection{The grid and its parameters}

Fix $n\ge 16384$ and put
\[
  L=\floor{\log_2 n},\qquad b=\operatorname{bits}(n)=L+1.
\]
Let $k$ be the least positive integer such that $n\le k^3 b$ and put
$C=k^2$. We will use
\begin{equation}\label{eq:grid-scale}
   8\le k,\qquad C\le n,\qquad n\le k^3 b\le 8n.
\end{equation}
Indeed, $512(m+1)\le 2^m$ for every integer $m\ge14$. This holds at
$m=14$ and follows at the next integer by doubling. Taking $m=L$ gives
$512b\le n$, so $7^3b<n$. By minimality, $(k-1)^3b<n$. Now
$k\le 2(k-1)$ gives $k^3b\le 8n$ and
$k^2\le 4(k-1)^2\le (k-1)^3<n$.

Label the vertices $0,\ldots,n-1$ and put vertex $v$ in column
$c(v)=v\bmod C$. All columns are nonempty. Each has at most $kb$
vertices, since $n\le Ckb$ and the vertices of a column have distinct
quotients $\floor{v/C}$ in $\{0,\ldots,kb-1\}$. Activate every vertex
independently with probability $1/k$. By \eqref{eq:grid-scale}, the
average over the columns of their expected loads is
$n/(Ck)=n/k^3\in[b/8,b]$.

\lean{\decl{Grid}{957}{Grid.choose\_scale},
  \decl{Grid}{909}{Grid.balanced\_capacity}}

From each vertex there is a unit arc to every vertex of the next
column, cyclically. Set $d(x,x)=0$. For $x\ne y$ let $d(x,y)$ be the
unique integer in $\{1,\ldots,C\}$ congruent to $c(y)-c(x)$ modulo $C$.
These are the shortest-path distances. Each arc advances one column,
and we can choose an intermediate vertex in every column along the way.
In particular the directed triangle inequality holds, and two distinct
vertices of the same column are at distance $C$ in either direction.
Write $I$ for this instance.

\lean{\decl{Grid}{47}{Grid.dist\_triangle},
  \decl{Lower}{24}{Lower.grid}}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.55cm,y=.59cm,>=Stealth,
 pt/.style={circle,fill=ink,inner sep=1.7pt},edge/.style={sea!65,thin,->}]
\foreach \x/\lab in {0/0,1/1,2/2,4/{C-2},5/{C-1}}{
 \node[font=\small] at (\x,4.25){$\lab$};
 \foreach \y in {0,1,2,3}\node[pt] (v\x\y) at (\x,\y){};
}
\foreach \x/\z in {0/1,1/2,4/5}{
 \foreach \i in {0,1,2,3}\foreach \j in {0,1,2,3}
 \draw[edge] (v\x\i) -- (v\z\j);
}
\node at (3,1.5){$\cdots$};
\draw[->,line width=.85pt,sea,rounded corners=5pt] (5,-.32) -- (5,-1) -- (0,-1) -- (0,-.32);
\node[fill=white,inner sep=2.5pt,text=sea,font=\small] at (2.5,-1)
 {all arcs from column $C-1$ to column $0$};
\end{tikzpicture}
\caption{The cyclic grid, with four vertices shown per column.
Returning to the same column to visit another customer costs a full turn.}
\label{fig:grid}
\end{figure}

\paragraph{Activation weights.}
For an activation vector $a\in\{0,1\}^n$ write $|a|$ for its number of
ones. For any cost $F$ on these vectors, independence gives
\begin{equation}\label{eq:grid-weights}
 k^n\E F=\sum_{a\in\{0,1\}^n}(k-1)^{n-|a|}F(a).
\end{equation}
The sum on the right is the quantity used in the integer calculation.
At each coordinate the active choice has weight $1$ and the inactive
choice weight $k-1$. Summing out a free coordinate gives a factor $k$,
so a prescribed pattern on $m$ coordinates with $t$ zeros has probability
$(k-1)^t/k^m$. Equation~\eqref{eq:grid-weights} also applies to any
function of the list of active vertices, obtained by reading the ones
in increasing label order.

We use the following elementary inequality twice. For integers $q\ge1$
and $0\le t<q$,
\begin{equation}\label{eq:grid-quarter}
                   (1-1/q)^t\ge 1/4 .
\end{equation}
Indeed, $(1-1/q)^u\ge1-u/q$ by induction on $u\ge0$. Split $t$ into
$\floor{t/2}$ and $\ceil{t/2}$. Each part is at most $q/2$, so the
two corresponding factors are each at least $1/2$.

\lean{\decl{Grid}{364}{Grid.cylinder},
  \decl{Grid}{416}{Grid.quarter\_inactive},
  \decl{Lower}{68}{Lower.normalize\_trials}}

\subsection{An adaptive tour}

\begin{lemma}\label{lem:post}
The grid satisfies $B(I)\le k^2(3b+1)$.
\end{lemma}
\begin{proof}
Let $X_j$ count the active vertices in column $j$ and put
$Y=\max_{0\le j<C}X_j$. For an active vertex $x$ let $r(x)$ count the
active vertices of its column with smaller labels. Visit the active
vertices in increasing order of
\[
                         s(x)=C r(x)+c(x).
\]
Thus the tour takes the first active customer of each nonempty column
in forward order, then the second of each column having one, and so on.
The integers $s(x)$ are distinct and lie in $[0,CY)$. For successive
vertices $x,y$ in this list, $s(y)-s(x)$ is positive and congruent to
$c(y)-c(x)$ modulo $C$, so it is at least $d(x,y)$. From the last vertex
$x$ back to the first $y$ the same argument applies to $CY+s(y)-s(x)$.
The bounds telescope to $CY$. This bound also holds for the empty and
singleton tours.

\lean{\decl{Grid}{862}{Grid.adaptive\_perm},
  \decl{Grid}{865}{Grid.adaptive\_bound}}

For a column of size $m_j\le kb$, independence gives
\[
    \E 2^{X_j}=(1+1/k)^{m_j}\le 4^b,
\]
since \eqref{eq:grid-quarter} with $q=k+1$ and $t=k$ gives
$(1+1/k)^k\le4$. As $C\le n<2^b$, we obtain
\[
    \E 2^Y\le\sum_{j=0}^{C-1}\E 2^{X_j}\le C4^b\le 2^{3b}.
\]
For nonnegative integers $y,h$ we have $y\le h+2^{y-h}$.
When $y>h$ this follows from $y-h\le2^{y-h}$.
Taking $y=Y$ and $h=3b$ yields $\E Y\le3b+1$.
The adaptive optimum is at most the cost of our list in each realization,
so $B(I)\le C\E Y$ proves the claim.
\end{proof}

\lean{\decl{Grid}{725}{Grid.expected\_peak},
  \decl{Grid}{896}{Grid.post\_bound},
  \decl{Lower}{102}{Lower.adaptive\_cost}}

\subsection{The cost of every fixed order}

We first show that any $k$ vertices force a large total distance even
when we may choose the cheaper direction separately for every pair.

\begin{lemma}\label{lem:pair}
For any set $U$ of $k$ vertices of the grid, write
$w(x,y)=\min\{d(x,y),d(y,x)\}$. Then
\[
                  \sum_{x\in U}\sum_{y\in U}w(x,y)\ge k^3/32 .
\]
The sum counts each unordered pair twice.
\end{lemma}
\begin{proof}
Let $a$ be the number of vertices of $U$ sharing their column with at
least one other vertex of $U$. Each of these $a$ vertices has a partner
at distance $k^2$ in both directions. If $a\ge k/4$, the double sum is
at least $ak^2\ge k^3/4$.

Suppose $a<k/4$ and put $r=\floor{k/8}$. Fix any $x\in U$.
Among the $k-a$ vertices $y$ alone in their column within $U$, at most
$r$ satisfy $d(x,y)<r$. Indeed, each possible value $0,\ldots,r-1$
determines the column of $y$ by addition modulo $C$, and hence determines
at most one such $y$. Subtraction gives the same bound for $d(y,x)<r$.
Consequently at least $k-a-2r\ge k/2$ vertices have $w(x,y)\ge r$.
Since $k\ge8$, we have $r\ge k/16$. The sum over $y$ is at least
$k^2/32$ for every $x$, as required.
\end{proof}

\lean{\decl{Grid}{58}{Grid.col\_right},
  \decl{Grid}{76}{Grid.col\_left},
  \decl{Grid}{195}{Grid.short\_count},
  \decl{Grid}{220}{Grid.pair\_bound}}

\begin{proposition}\label{pr:lower}
Every fixed order of $I$ has expected cost at least $n/512$. In particular,
for all $n\ge16384$,
\[
            L\,\AG_{\rm eq}(n)^3\ge \frac{n}{2\cdot 16384^3}.
\]
\end{proposition}
\begin{proof}
\emph{Reindexing.}
Choose a linearization $\pi(0),\ldots,\pi(n-1)$ of the fixed order.
Here $\pi$ maps positions to vertex labels. It is a permutation, and
we may extend it to the natural numbers by fixing all indices at least
$n$. Put $\gamma(i)=c(\pi(i))$ and define $d_\gamma$ on positions by
the same displacement rule as for $d$. Injectivity of $\pi$ ensures
$d_\gamma(i,j)=d(\pi(i),\pi(j))$, including the distinction between
equal positions and distinct positions in the same column.

For an activation vector $a$ on labels let $a'_i=a_{\pi(i)}$.
The active list of the order $\pi$ is the image under $\pi$ of the
increasing list of positions active in $a'$. This correspondence also
preserves the closing arc. The map $a\mapsto a'$ permutes the vectors
in \eqref{eq:grid-weights} without changing their weights, since
$|a'|=|a|$. Equivalently, a swap of two coordinates merely interchanges
two finite weighted sums with the same weights $1,k-1$.
Thus we can compute the expected cost by activating the positions
independently with probability $1/k$ and using $d_\gamma$.

\lean{\decl{Grid}{1224}{Grid.exchangeable},
  \decl{Grid}{1230}{Grid.cycle\_map},
  \decl{Grid}{1281}{Grid.reindex}}

\emph{Charging pairs within blocks.}
For distinct positions $i,j$, let $Z_{ij}$ equal $d_\gamma(i,j)$
if both positions are active and the open cyclic interval from $i$ to
$j$ contains no active position. Otherwise set $Z_{ij}=0$, and set
$Z_{ii}=0$. When at least two positions are active, each contributes
exactly its arc to the next active position, including the last-to-first
arc. For zero or one active position all terms vanish. Thus in every
realization the cost is $\sum_{i,j} Z_{ij}$.

\lean{\decl{Grid}{1136}{Grid.cost\_eq\_cycle},
  \decl{Lower}{88}{Lower.fixed\_cost}}

Partition the first $k\floor{n/k}$ positions into successive blocks
of size $k$. In one block $U$, take $i<j$ and put $t=j-i-1$.
Requiring the two endpoints to be active and the $t$ intervening
positions to be inactive prescribes exactly $t+2$ bits. Hence
\[
  \E Z_{ij}=d_\gamma(i,j)\,k^{-2}(1-1/k)^t
       \ge \frac{d_\gamma(i,j)}{4k^2}
\]
by \eqref{eq:grid-quarter}, since $0\le t\le k-2$. Apply
\lemref{lem:pair} to the vertices $\pi(U)$. For each distinct pair,
the expected charge from the earlier position to the later one is
at least the smaller distance divided by $4k^2$. Adding the nonnegative
reverse charge gives a bound valid for either ordering of the pair. Hence
\[
 \begin{aligned}
 \frac{k^3}{32}
 &\le \sum_{i,j\in U}\min\{d_\gamma(i,j),d_\gamma(j,i)\}\\
 &\le 4k^2\sum_{i,j\in U}\E(Z_{ij}+Z_{ji})
 =8k^2\sum_{i,j\in U}\E Z_{ij}.
 \end{aligned}
\]
Each full block therefore contributes at least $k/256$ in expectation.
The ordered pairs used in different blocks are disjoint, and every
omitted charge is nonnegative. For $q=\floor{n/k}\ge1$,
$n<(q+1)k\le2qk$, giving $P(I)\ge qk/256\ge n/512$.

\lean{\decl{Grid}{462}{Grid.edge\_prob},
  \decl{Grid}{520}{Grid.block\_bound},
  \decl{Grid}{579}{Grid.fixed\_lower}}

\emph{Comparing the optima.}
For each realization, any arc between two active vertices costs at
most $\opt(A)$ by following the optimal cycle from one vertex to the
other and applying the directed triangle inequality. A restricted order
has at most $n$ arcs, so $P(I)\le nB(I)$. The fixed-order bound thus
implies $B(I)>0$. By \lemref{lem:post} and \eqref{eq:grid-scale},
\[
 kB(I)\le k^3(3b+1)\le4k^3b\le32n\le16384\,P(I).
\]
Finally $n\le k^3 b\le 2Lk^3$. Cubing the comparison of the two
optima yields
\[
  \frac{n}{2\cdot16384^3}
      \le L\left(\frac{P(I)}{B(I)}\right)^3
      \le L\,\AG_{\rm eq}(n)^3 .
\]
The last inequality holds because $I$ has a common activation probability.
\end{proof}

\lean{\decl{Grid}{988}{Grid.gap\_witness},
  \decl{Lower}{123}{Lower.scale},
  \decl{Lower}{138}{Lower.transfer},
  \decl{Lower}{193}{lowerEqual}}
\section{Preliminaries for the upper bound}\label{sec:pre}

Write $p(U)=\sum_{v\in U}p_v$ for the activation mass of $U$, using
the same notation for a list of distinct vertices.
We call a vertex $o$ with $p_o=1$ a depot. For a fixed list $\ell$
of distinct nondepot customers let $C_o(\ell)$ be the expected length
of the walk from $o$ through the active members of $\ell$ in order
and back to $o$. A list need only cover part of the customer set.

\subsection{Shortcutting and normalization}

\begin{lemma}[Designated visits]\label{lem:visits}
If a walk from $o$ to $o$ contains the active members of $\ell$ as
a subsequence, its length bounds the realized cost of $\ell$ from
above. Additional visits, including repetitions, are allowed.
Consequently lists on disjoint sets can be concatenated at an expected
cost at most the sum of their expected costs. For any instance,
\begin{equation}\label{eq:sandwich}
                    0\le B(I)\le P(I)\le n B(I).
\end{equation}
\end{lemma}
\begin{proof}
Keep only the endpoints and the designated occurrences. Replacing
each intervening subwalk by its direct arc cannot increase length,
by induction on the number of edges and the triangle inequality.
In particular we can delete intermediate depot visits. The walk
used for the comparison may depend on the realized set, provided
the list itself is fixed.

For the last claim, the minimum tour on $A$ is no more expensive
than any restricted order. Conversely, each arc of that order costs
at most $\opt(A)$, by shortcutting the forward part between its ends
on an optimum tour of $A$. There are at most $n$ arcs. The statements
also hold for $|A|\le1$. Take expectations and minimize over orders.
\end{proof}
\lean{\decl{Route}{74}{Route.shortcut},
  \decl{Route}{147}{Route.arc\_cycle},
  \decl{Model}{173}{Model.batches},
  \decl{Model}{164}{Model.sandwich}}

\begin{lemma}[Depot reduction]\label{lem:depot}
If $p(V)\le1/2$, every order has expected cost at most $2B$.
If $p(V)\ge1/2$, some vertex of positive activation probability can
be made certain, increasing $B$ by a factor of at most six and
weakly increasing $P$.
\end{lemma}
\begin{proof}
For the first claim, sum $p_up_v d(u,v)$ over ordered pairs $u\ne v$.
This upper bounds the expected cost of any order, since using such
an arc requires both endpoints. For each unordered pair, the event
that precisely these two vertices are active has probability at least
$p_up_v(1-p(V))$, by independence and the union bound. The optimum
on that event pays both directions. Summing over the mutually exclusive
events gives at least half the preceding upper bound.

For the second claim we use a detour argument as in
\cite[Section~4.2]{CPT}. Define the nonnegative loss
\[
 h(U,x)=\max\{0,\opt(U)-2\opt(U\setminus\{x\})\}.
\]
Fix one optimal tour on $U$. If $|U|\ge2$ and $x\in U$ has predecessor
$y$ and successor $z$, take an optimal tour of $U\setminus\{x\}$
and at $y$ insert the excursion $y,x,z,y$. The last arc costs at most
$\opt(U\setminus\{x\})$ by shortcutting, including when $y=z$.
Thus $h(U,x)\le d(y,x)+d(x,z)$. Each arc receives two charges, so
$\sum_{x\in U}h(U,x)\le2\opt(U)$, also true for $|U|\le1$.

The value $h(A\cup\{x\},x)$ is independent of the activation of $x$.
It agrees with $h(A,x)$ when $x$ is active. Hence
\[
 \sum_xp_x\E h(A\cup\{x\},x)
       =\E\sum_{x\in A}h(A,x)\le2B .
\]
Some $o$ of positive probability has expectation at most
$2B/p(V)\le4B$. By definition of the loss and monotonicity of the
optimum under inclusion,
$\opt(A\cup\{o\})\le2\opt(A)+h(A\cup\{o\},o)$.
This proves the factor six. Forcing $o$ cannot reduce the cost of
any given order, again by shortcutting, so the same holds for $P$.
\end{proof}
\lean{\decl{Depot}{162}{Depot.small\_mass},
  \decl{Depot}{212}{Depot.detour},
  \decl{Depot}{287}{Depot.loss\_bound},
  \decl{Depot}{419}{Depot.loss\_sum},
  \decl{Depot}{485}{Depot.large\_mass\_pos},
  \decl{Depot}{507}{Depot.reduction}}

Suppose $P\le C$ for every normalized instance with $B=1$ and a
depot, where $C\ge1$ depends only on $n$. Then $P\le6CB$ in general.
Indeed, apply \lemref{lem:depot} and divide distances in the resulting
depot instance by its adaptive cost. Both costs scale linearly since
expectation and finite minimization commute with positive scaling.
A zero adaptive cost is covered by \eqref{eq:sandwich}.
\lean{\decl{Force}{116}{Model.P\_scale},
  \decl{Force}{124}{Model.B\_scale},
  \decl{Cubic}{148}{Cubic.transfer}}

\subsection{Reference tours and two inexpensive sets}

Assume for now that $o$ is certain and $B\le1$. For any fixed
$S\subseteq V\setminus\{o\}$ take a fresh product sample and restrict
it to $S$, obtaining $X$. Call $X$ the \emph{reference sample} and
let $R_X$ be a shortest depot tour on $X$, with ties broken by a
fixed rule. The actual service set $A$ is independent of this sample.
Writing $M=p(S)$, we have
\begin{equation}\label{eq:sample}
 \E d(R_X)\le B\le1,\qquad
 \E |X|=M,\qquad \E (|X|-M)^2=\sum_{v\in S}p_v(1-p_v)\le M.
\end{equation}
For the first bound rotate an optimum on the full sample to start at
$o$ and shortcut to $X$. The other two follow by summing indicators
and using independence to cancel the mixed terms in the variance.
\lean{\decl{WindowProduct}{642}{Model.reference\_mean},
  \decl{WindowProduct}{526}{Model.count\_variance},
  \decl{Reference}{18}{Target.tour}}

\begin{lemma}[Far and heavy customers]\label{lem:far}
Let $r_v=d(o,v)+d(v,o)$. The far customers $F=\{v:r_v>4\}$ cost
at most $4/3$ in any fixed order from the depot, in expectation.
The other nondepot customers are called near. Any two are at distance
at most eight, and a near set of mass $M$ can be served for at most
$4M$ in expectation. For a positive integer $K$, call a nondepot
customer heavy at this scale if $p_v\ge 1/K$. Any set of these heavy
customers admits an order of expected cost at most $KB$.
\end{lemma}
\begin{proof}
Any tour containing $o,v$ costs at least $r_v$, hence the probability
of activating any far customer is at most $1/4$. Independence gives
$\Pr(A\cap F=\{v\})\ge3p_v/4$ for $v\in F$. These events are
disjoint and imply a cost at least $r_v$, giving
$\sum_{v\in F}p_vr_v\le4B/3$. Concatenate singleton trips.
The same construction costs at most $4M$ for a near set. For near
$u,v$ use $d(u,v)\le d(u,o)+d(o,v)\le8$.

For the last assertion give each customer in the set an independent
uniform color among $K$ colors. Within each given color the membership
indicators are independent with probability $1/K$. The expected
optimum from the depot through that color is at most $B$, since we
can obtain this law by independently retaining an active customer
$v$ with probability $1/(Kp_v)$ and deleting the others. Thus some
coloring has sum of optimal lengths at most $KB$. Fix this coloring
and the optimal orders of the full color classes before service.
Restricting each order and shortcutting between classes proves the bound.
\end{proof}
\lean{\decl{Far}{147}{Far.trip\_sum},
  \decl{Far}{185}{Far.any\_order},
  \decl{Far}{43}{Far.diameter},
  \decl{WindowProduct}{686}{Model.singleton\_bound},
  \decl{Heavy}{81}{Heavy.color\_budget},
  \decl{Heavy}{129}{Heavy.heavy}}

\subsection{A simultaneous estimate for windows}

A window is a list of 100 distinct members of $X$. Its span is the
length from its first visit to its last along this list. We use
families of windows in which no customer belongs to two windows.
The sets from which we draw customers for service may overlap.

\begin{lemma}[Count tail]\label{lem:counts}
For a fixed set of mass $\mu$, let $H$ count its sampled members.
If $a\ge1$ and $b\ge0$ are integers and $\mu\le as$, $s\ge0$, then
\[
                  \Pr(H\ge a+b)\le s^b .
\]
In particular, for at most $n\le N^{100}$ fixed sets, each of mass
at most $2N$, where $N\ge4000$ is an integer, the probability that
some set has at least $4N$ hits is at most $1/16$.
\end{lemma}
\begin{proof}
Induct on $b$, the case zero being immediate. On $H\ge a+b+1$ at
least $a$ sampled vertices $v$ have at least $a+b$ other hits.
By independence of $v$ from those others and the induction hypothesis
on the set with $v$ deleted,
$a\Pr(H\ge a+b+1)\le\sum_v p_vs^b\le as^{b+1}$.
For the second assertion use $a=3N$, $b=N$, $s=2/3$ and a union
bound. With $m=\floor{N/100}\ge40$,
$2N\le200(m+1)\le(3/2)^m$. The second inequality holds at 40
and persists since $(m+2)/(m+1)\le3/2$. Consequently
$16N^{100}(2/3)^N\le[2N(2/3)^m]^{100}\le1$.
\end{proof}
\lean{\decl{Windows}{810}{Windows.independent\_tail},
  \decl{CellTail}{43}{CellTail.one\_cell},
  \decl{CellTail}{70}{CellTail.polynomial},
  \decl{CellTail}{91}{CellTail.uniform\_ge}}

\begin{lemma}[Simultaneous packing]\label{lem:packing}
Fix a family of $m$ candidate sets in $S$ and $s>0$ with
$2ms^{50}\le1$. Except on a reference event of probability at most
$2ms^{50}$, the following holds for every list of disjoint windows,
each equipped with a family label whose set contains all its visits.
Labels may repeat. At least half of the windows can receive mutually
disjoint groups drawn from their respective candidate sets in either
of the following settings.
\begin{enumerate}[label=(\roman*)]
\item If $p_v\le s$ on $S$, each group has mass between $s$ and $2s$.
\item If $s=g/k$ for $k>0$ and an integer $g\ge1$, and $p_v\le1/k$
on $S$, each group has exactly $g$ customers.
\end{enumerate}
\end{lemma}
\begin{proof}
For an ordered choice of $r\ge1$ labels whose union has mass at most
$4rs$, the chance of at least $100r$ hits in that union is at most
$s^{50r}$, by \lemref{lem:counts} with $a=b=50r$. Sum over at most
$m^r$ choices at each $r$. Only $100r\le |S|$ can contribute, so the
finite geometric sum is at most $2ms^{50}$. Outside that event every
$r$ selected windows have union of candidate mass greater than $4rs$,
since the $100r$ visits are distinct.

Process the windows in order. Whenever the unused candidates have
mass at least $s$, take a prefix reaching $s$ in case (i), or take
$g$ members in case (ii). In (i) the last addition is at most $s$.
In (ii) at least $g$ members are available and their chosen group
has mass at most $s$. Otherwise leave the window unassigned. If $r>0$
windows failed and $h$ succeeded, the failed union is covered by all
assigned customers together with the unused candidates of those
windows at failure. Its mass is at most $2hs+rs$. If $r\ge h$ this
contradicts the strict lower bound $4rs$. This proves the assertion.
\end{proof}
\lean{\decl{WindowProduct}{83}{Model.product\_simultaneous},
  \decl{Windows}{286}{Windows.expansion\_of\_sample},
  \decl{Windows}{162}{Windows.assignments},
  \decl{Windows}{191}{Windows.easy\_assignments},
  \decl{Windows}{227}{Windows.light\_assignments}}

\begin{lemma}[Replacement cost]\label{lem:replacement}
Let $w$ disjoint windows be given in an order such that the depot
walk through their concatenation costs at most $H_0$. Write $x,y$
and $\lambda$ for the endpoints and span of each window. Assign
mutually disjoint subsets of $S$ to some of the windows as groups,
with an arbitrary order within each. Fix all choices before service.
For $s,\tau,D\ge0$ the list of groups concatenated in window order
has the following bounds, counting unassigned windows in $w$.
\begin{enumerate}[label=(\roman*)]
\item If each group has mass at most $s$, with $d(x,v),d(v,y)\le\tau$
for all its members and $d(y,x)\le2D$, the expected cost is at most
$H_0+w(2\tau s+(D+\tau)s^2)$.
\item If each group has mass at most $2s$, with
$d(x,v)+d(v,y)\le\lambda$ for each member and all directed distances
within a group at most eight, it is at most $2H_0+16ws^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
Keep $x,y$ as auxiliary visits. Treat an unassigned window as having
an empty group. If the group is inactive, use
$d(x,y)\le\lambda$. Otherwise insert its active members between
$x,y$. For a group of mass $a$ and active count $t$,
\[
 \Pr(t>0)\le a,\qquad \E(t-1)_+\le \E\binom t2
               =\sum_{\{u,v\}}p_up_v\le a^2/2,
\]
where the sum is over unordered distinct pairs. In (i) the two
end legs cost at most $2\tau$ in total. Each internal arc costs at
most $2\tau+2D$ via $y,x$. Add the expected charges to the original
span to get $\lambda+2\tau s+(D+\tau)s^2$ as an upper bound.
In (ii) the end legs together cost at most $2\lambda$ and
the internal arcs cost at most $8(t-1)_+$. Thus the expected local
cost is at most $2\lambda+16s^2$. Sum over the disjoint windows,
retain connecting subwalks, and apply \lemref{lem:visits} to delete
all auxiliary visits, including any inactive or repeated endpoints.
\end{proof}
\lean{\decl{Windows}{566}{Windows.expected\_window},
  \decl{Windows}{654}{Windows.expected\_schedule},
  \decl{Windows}{715}{Windows.easy\_windows},
  \decl{Windows}{750}{Windows.light\_windows}}

\begin{lemma}[Light step]\label{lem:lightstep}
Suppose $S$ consists of near customers, $M=p(S)\ge400$, $p_v\le s$
on $S$, $s>0$, and $2|S|^3s^{50}\le1/4$. There is a fixed list
$\ell$ in $S$ with
\[
             p(\ell)\ge Ms/800,\qquad C_o(\ell)\le8+16Ms^2.
\]
\end{lemma}
\begin{proof}
Use the family of at most $|S|^3$ sets
\[
  \{v\in S:d(x,v)+d(v,y)\le d(x,z)+d(z,y)\},\qquad x,y,z\in S .
\]
By \eqref{eq:sample} the probabilities of $d(R_X)>4$ and of
$|X|\notin[M/2,2M]$ are at most $1/4$ and $4/M$, respectively.
These and the exceptional probability of \lemref{lem:packing} sum
to less than one. Fix a reference sample avoiding all three events.
Divide its customer order into consecutive windows, dropping the
last incomplete group. Their number $w=\floor{|X|/100}$ lies between
$M/400$ and $M$, since $|X|\ge200$.

For each window choose $z\in S$ maximizing $d(x,z)+d(z,y)$ subject
to this value being at most its span. The first endpoint qualifies.
Every window visit qualifies by shortcutting the two parts of the
window. Thus the corresponding candidate set contains all 100 visits
and all its elements satisfy the span constraint.
Apply \lemref{lem:packing}(i) and \lemref{lem:replacement}(ii).
The selected mass is at least $ws/2\ge Ms/800$ and the cost at most
$8+16ws^2\le8+16Ms^2$. The choice of sample and groups precedes
service, so every estimate for $A$ retains its original product law.
\end{proof}
\lean{\decl{WindowProduct}{327}{Model.lightSet},
  \decl{WindowProduct}{481}{Model.complete\_windows},
  \decl{WindowProduct}{449}{Model.light\_iteration},
  \decl{WindowProduct}{660}{Model.normalized\_light\_step}}
\section{Reduction to a batch of comparable probabilities}\label{sec:batch}

A \emph{batch} is a list $\ell$ of distinct customers whose order is
fixed before activation. Write $C_o(\ell)$ for its expected cost from
the depot $o$ and back. We use $p(S)=\sum_{v\in S}p_v$ for the mass of
a set and $p(\ell)$ for the mass of the customers in a batch.
Throughout the reduction $n$ counts all vertices of the instance,
including the depot. It stays fixed as customers are removed.

\begin{lemma}[Batch lemma]\label{lem:batch}
Suppose $B=1$, $o\in V$, $p_o=1$ and $L=\floor{\log_2 n}\ge819200$.
Let $T,k$ be real numbers with
\[
   400\le T,\qquad L\le T,\qquad n\le T^3L\le8n.
\]
Let $S\subseteq V\setminus\{o\}$ have mass $M=p(S)$, with $r_v\le4$
for every $v\in S$. Suppose
\begin{equation}\label{eq:range}
   T\le k\le2TL,\qquad
   \frac1{2k}<p_v\le\frac1k\quad(v\in S),\qquad
   M\ge\frac{T^2}{L^8}.
\end{equation}
For every integer $1\le g\le L^{12}$, put
$u(g)=1+\floor{\log_2 g}$. There is a batch $\ell$ drawn from $S$ with
\begin{equation}\label{eq:batchcost}
   Mg\le20000|\ell|,\qquad
   k^2L\,C_o(\ell)\le10^8\bigl(k^2L+Mg^2u(g)\bigr).
\end{equation}
\end{lemma}

\lean{\decl{Batch}{14}{Target.Input},
  \decl{Batch}{37}{Target.Success},
  \decl{Extraction}{54}{Target.batch\_at}}

Sections~\ref{sec:windows}--\ref{sec:assembly} prove the lemma.
Here we show how to use it. As the mass of a probability band falls,
we can afford larger values of $g$ while keeping the expected cost of
each batch bounded by a constant. This raises the guaranteed fraction
of the remaining mass that a batch covers. We combine the leftovers
from all bands and order them together.

\subsection{Ordering the remainder}

\begin{lemma}[Light remainder]\label{lem:tail}
Suppose $o\in V$, $p_o=1$, $B\le1$, $K\ge400$ and $n\le K^4$.
Let $S\subseteq V\setminus\{o\}$ consist of customers with $r_v\le4$
and $p_v\le1/K$. For any integer $q\ge0$ with
\[
     R=\frac{q}{6400}\le K,\qquad M=p(S)\le R^2,
\]
there is an order $\ell$ of all of $S$ with $C_o(\ell)\le24q+4K$.
\end{lemma}
\begin{proof}
We induct on $q$, allowing $S$ to vary. If $M\le K$, singleton trips
cost at most $4M\le4K$ in expectation. This covers $q=0$ as well.
Suppose then that $M>K$. Put $\delta=1/6400$. If $M\le(R-\delta)^2$,
the result follows immediately by induction with $q-1$.

In the remaining case take $s=1/R$. Since $R\le K<M\le R^2$, every
$p_v$ on $S$ is at most $s$, and $Ks^2\le Ms^2\le1$. In particular,
\[
  8|S|^3s^{50}\le 8K^{12}s^{50}\le (Ks^2)^{25}\le1.
\]
Thus $2|S|^3s^{50}\le1/4$. All directed distances in $S$ are at most
eight by the bound on $r_v$, and $M\ge400$. The light step of
\secref{sec:pre} gives a batch of cost at most $8+16Ms^2\le24$ and
mass $\Delta\ge M/(800R)$. Since $R\ge1$ and
$M>(R-\delta)^2\ge R^2/4$, we have $\Delta\ge R/3200=2R\delta$.
The remaining mass satisfies
\[
    M-\Delta\le R^2-2R\delta\le (R-\delta)^2.
\]
All pointwise hypotheses persist on the remaining set. Prepending
the batch to the order given by induction costs at most
$24+24(q-1)+4K$, as required.
\end{proof}

\lean{\decl{WindowProduct}{660}{Model.normalized\_light\_step},
  \decl{Cubic}{60}{Cubic.thin}}

\subsection{Choosing the scales and the batches}

\begin{proposition}\label{prop:reduction}
Assume \lemref{lem:batch} and put
$A_0=2600\cdot10^8\cdot40000+307212$.
For every instance with $L=\floor{\log_2 n}\ge819200$,
\[
                         LP^3\le8(6A_0)^3 n B^3 .
\]
\end{proposition}
\begin{proof}
Choose $T$ to be the least positive \emph{integer} with $n\le T^3L$.
We have $64L^4\le2^L$ for all integers $L\ge128$. This holds at $128$,
and in each step the left side grows by a factor at most $(9/8)^4<2$.
Thus $(4L)^3L\le n$, so $T\ge4L\ge400$. Minimality gives
$(T-1)^3L<n$, and $T\le2(T-1)$ gives $T^3L\le8n$. Put
\[
   J=1+\floor{\log_2 L},\qquad H=10L.
\]
Then $L\le2^J\le2L$. Also $L<2^L$ gives $J\le L$ and
$L^9<2^{9L}\le2^H$.

\lean{\decl{Scales}{16}{Scales.fourth\_power},
  \decl{Scales}{29}{Scales.threshold},
  \decl{Scales}{52}{Scales.dyadic}}

First suppose that $B=1$ and $p_o=1$. By \secref{sec:pre}, the far
customers with $r_v>4$ cost at most $4/3$ in expectation. Among the
near customers, those with $p_v\ge1/(2T)$ have an order of expected
depot cost at most $2T$, by the bound for heavy customers with $K=2T$.
The remaining customers all have $p_v\le1/T$. For $0\le j<J$ take the
band
\[
        \frac1{2k}<p_v\le\frac1k,\qquad k=T2^j .
\]
The band $j=0$ is empty after the heavy customers have been removed.
The bands are disjoint, and the customers below them have
$p_v\le1/(T2^J)$. In each band $T\le k\le2TL$ and the initial mass is
at most $n/k\le T^2L/2^j$.

Work within one band. While its remaining mass $M$ is at least
$F=T^2/L^8$, set $z=k^2L$ and take
\begin{equation}\label{eq:chooseg}
            g=\ceil{(z/M)^{2/5}}.
\end{equation}
Indeed, $M\le T^3L/k\le z$ and
$z\le4T^2L^3\le4ML^{11}\le ML^{13}$. Thus $g$ is the least positive
integer with $z^2\le M^2g^5$, and $L^{12}$ is an integer satisfying
that inequality. We also have $M^2g^5\le32z^2$. This follows from
$M\le z$ if $g=1$, and otherwise from minimality and $g\le2(g-1)$.

For $d=\floor{\log_2 g}$ we have $(d+1)^2\le4\cdot2^d\le4g$.
The first inequality holds directly for $d=0,1,2$ and propagates
because $(d+2)^2\le2(d+1)^2$ for $d\ge2$. Consequently
\[
    \bigl(Mg^2u(g)\bigr)^2\le4M^2g^5\le128z^2\le(12z)^2 .
\]
Apply \lemref{lem:batch} to the remaining customers in the band,
and remove the resulting batch $\ell$. With $\beta=10^8$ and
$\alpha=40000$, its cost and removed mass $\Delta$ satisfy
\[
  C_o(\ell)\le13\beta,\qquad
  \Delta=p(\ell)\ge\frac{|\ell|}{2k}\ge\frac{Mg}{\alpha T2^j}.
\]
Each call removes at least one customer, so the procedure terminates.

\lean{\decl{Round}{46}{Round.rounded},
  \decl{Round}{100}{Round.log\_bound},
  \decl{Budget}{68}{Budget.overhead}}
\lean{\decl{Reduction}{22}{Target.local\_of\_batch},
  \decl{Dyadic}{94}{Dyadic.take\_one}}

\paragraph{Summing the costs.}
Within band $j$, group calls according to their starting mass $M$.
For $0\le h<H$, the group indexed by $h$ contains the calls with
\[
       m_{jh}/2<M\le m_{jh},\qquad
       m_{jh}=\frac{T^2L}{2^j2^h}.
\]
The initial mass is at most $m_{j0}$ and $m_{jH}<F$ since $2^H>L^9$.
Thus each call belongs to exactly one group. The sum of the masses
removed by that group is at most $m_{jh}$, even if its last batch
takes the remaining mass well below $m_{jh}/2$. Indeed, all these
batches are disjoint subsets of the customers present at the start
of the group's first call.

Fix such a call and write $m=m_{jh}$. We have $z/M\ge z/m=2^{3j+h}$,
so $g^5\ge2^{6j+2h}$. For $\rho=9/10$, both $2\rho^5$ and $4\rho^5$
are at least one. It follows that
\[
   (g\rho^{j+h})^5\ge2^{5j}(2\rho^5)^j(4\rho^5)^h\ge2^{5j}.
\]
Multiplying $2^j\le g\rho^{j+h}$ by $m\le2M$ gives
\[
     m2^j\le2Mg\rho^{j+h}\le2\alpha T2^j\Delta\rho^{j+h}.
\]
Hence $m\,C_o(\ell)\le26\beta\alpha T\Delta\rho^{j+h}$.

\lean{\decl{Dyadic}{66}{Dyadic.growth},
  \decl{Budget}{46}{Budget.decay},
  \decl{Budget}{102}{Budget.per\_call}}

Summing over the group and dividing by $m$ gives a cost of at most
$26\beta\alpha T\rho^{j+h}$. Each finite geometric sum with ratio
$\rho$ and first term one is at most ten. Summing first over $h$ and
then over $j$ bounds the cost of all batches by
\[
    \sum_{j=0}^{J-1}260\beta\alpha T\rho^j\le2600\beta\alpha T.
\]
The mass left in the bands is at most $JF\le T^2$. Below the bands
the mass is at most $n/(T2^J)\le T^2$. Thus the combined remainder
has mass at most $2T^2$.

\lean{\decl{Budget}{126}{Budget.layer},
  \decl{Dyadic}{241}{Dyadic.exhaust},
  \decl{Bands}{95}{Bands.collect}}

\paragraph{Completing the order.}
Take $K=2T$ and $q=6400K$. All remaining customers have $p_v\le1/K$
and $r_v\le4$, their mass is at most $K^2$, and
$n\le T^3L\le T^4\le K^4$. By \lemref{lem:tail} their expected cost is
at most $24\cdot6400K+4K=307208T$. The orders of the far customers,
the heavy near customers, all batches and the remainder are
fixed before activation and together list each nondepot customer
once. Concatenating them at the certain depot and shortcutting gives
\[
   P\le\frac43+2T+2600\beta\alpha T+307208T\le A_0T.
\]
The bound depends only on $n$. The depot reduction in
\secref{sec:pre} therefore applies with $C=A_0T\ge1$, yielding
$P\le6A_0TB$ for a general instance. Cubing and using $T^3L\le8n$
gives $LP^3\le(6A_0)^3T^3LB^3\le8(6A_0)^3nB^3$.
\end{proof}

\lean{\decl{Reduction}{61}{Target.normalized},
  \decl{Cubic}{148}{Cubic.transfer},
  \decl{Reduction}{123}{Target.upper\_fixed}}

\section{An ordered partition and short windows}\label{sec:windows}

Fix an instance of \lemref{lem:batch}. Let $X$ be the set of active
customers in $S$ in a reference sample. For each possible $X$, fix a
shortest depot tour $R_X$ visiting the members of $X$ once each, with
ties broken by a fixed rule. The depot is always active. Taking an
optimal tour of all active vertices and shortcutting to $X$ and the
depot gives
\[
                        \E d(R_X)\le B=1 .
\]
Here $d(R_X)$ includes both depot legs. The reference sample will help
us choose a batch. Its expected service cost $C_o$ will always be
computed with a fresh sample.

We seek short stretches of the tour on which even the return trip
is cheap. If a sample contains many such stretches, we can use the
packing lemma to find groups of customers for the batch. An ordered
partition will give one source of cheap returns and will also control
how often the tour moves backward in the block order.

\subsection{Choosing the scales}

Write $u=u(g)$, put $s=g/k$ and define
\begin{equation}\label{eq:scales}
\begin{gathered}
  D=\frac{10^8u}{L},\qquad Q=L^6,\qquad
  N=2^{\floor{L/100}+1},\qquad P_*=2^{\floor{L/1000}},\\
  \tau=\frac{k}{100N^3Mg},\qquad \eta=N^2\tau,\qquad
  \varepsilon=2|S|^2s^{50}.
\end{gathered}
\end{equation}
The diameter $D$ sets the price of a return. The parameter $N$ sets
the mass scale for cells and the number of cells in a region.
The choice of $\tau$ limits what we will spend on short moves
while allowing few visits to be lost on longer stretches.

\begin{lemma}[Scale bounds]\label{lem:scale}
The parameters in \eqref{eq:scales} satisfy
\[
\begin{gathered}
 M\ge 2N^2,\qquad M\ge400,\qquad s\le1,\qquad
 \varepsilon\le1/16,\qquad n\le N^{100},\\
 N\ge\max\{4000,3000Q,10gQ,10^5Q^2\},\qquad
 960(2Q^2+1)QP_*\le N,\\
 10^5 N^2\le M\tau,\qquad 4N\eta+2\tau\le D,\qquad
 100N\eta Ms=1,\qquad \tau Ms\le1 .
\end{gathered}
\]
For every integer $q$ with $0\le q\le1+4/D$ we have $10^q\le P_*$.
\end{lemma}
\begin{proof}
Let $m=\floor{\log_2 L}$. For $m\ge17$ we have
$4096(m+1)\le2^m$, by induction starting at $17$. This applies
since $L\ge819200$, and gives
\[
  L^{4096}\le 2^{4096(m+1)}\le2^L\le n\le T^3L\le T^4 .
\]
Thus $L^{1024}\le T$. In particular $g^{50}\le L^{600}\le k$,
so $s\le1$. Since $|S|\le n\le k^4$ and $32\le k$,
\[
                32|S|^2g^{50}\le k^{10}\le k^{50}.
\]
This proves the bound on $\varepsilon$.

The dyadic rounding gives
$n\le N^{100}\le2^{100}n$ and $P_*^2\le N$. Combining these bounds
with the estimates on $n$ gives $L^{40}\le N$ and $N^{25}\le 2^{25}T$.
In particular $N$ dominates all four terms in the maximum, since
$Q=L^6$ and $g\le L^{12}$. Also
\[
      960(2Q^2+1)Q\le2880L^{18}\le L^{19}\le\sqrt N ,
\]
giving the bound with $P_*$. For the assertion about $q$, use
$DL\ge32000$ to get $q\le1+L/8000\le L/4000$.
Thus $4q\le\floor{L/1000}$ and $10^q\le2^{4q}\le P_*$.

To bound $M\tau$ from below, use $g^5\le T$ and
$(10^7)^5 2^{25}\le819200^8\le T$. They give
\[
           (10^7N^5g)^5\le (10^7)^5 2^{25}T^2\le T^3\le k^5 .
\]
Hence $M\tau=k/(100N^3g)\ge10^5 N^2$. In the other direction,
$L^{10}\le T$ and \eqref{eq:range} give
\[
       kL\le2TL^2\le2T^2/L^8\le2Mg .
\]
Consequently $N^3\tau L\le1/50$, so $\tau\le1$ and
$4N\eta+2\tau\le6N^3\tau\le D$. In particular $M\ge10^5N^2$.
The identities $100N\eta Ms=1$ and $\tau Ms=1/(100N^3)$ follow by
substitution.
\end{proof}

\lean{\decl{RegularScale}{72}{Target.regular\_scale},
  \decl{CutScale}{143}{Target.cut\_scale},
  \decl{Assembly}{74}{Assembly.exp\_cap}}

\subsection{An ordered partition from weighted arcs}

Number the blocks of an ordered partition of $S$ consecutively from
zero. An arc is \emph{backward} if both endpoints belong to $S$ and
the tail lies in a strictly later block than the head. The diameter
of a block is the maximum of $d(x,y)$ over all ordered pairs of its
members.

\begin{lemma}[Ordered partition]\label{lem:partition}
For a nonempty finite $S$ let $h=1+\floor{\log_2|S|}$. Given a finite
family of arcs $e=(u_e,v_e)$ with weights $w_e\ge0$, put
$q_e=w_e d(u_e,v_e)$ and $C=\sum_e q_e$. Endpoints may lie outside
$S$. For every $D>0$ there is an ordered partition of $S$ into
blocks of diameter at most $D$ with
\[
          \sum_{e\ \mathrm{backward}}w_e
          \le \frac{4h(1+2h)}{D}\,C .
\]
\end{lemma}
\begin{proof}
We first record a finite averaging argument. Write $z_+=\max\{0,z\}$.
For real pairs $(x_e,y_e)$ and $a<b$, suppose that
$\sum_e w_e(y_e-x_e)_+\le K(b-a)$. Then some $t\in[a,b)$ satisfies
\begin{equation}\label{eq:cut-threshold}
                     \sum_{x_e\le t<y_e}w_e\le K .
\end{equation}
Indeed, set
\[
  A(t)=\sum_e w_e\bigl(y_e-\max\{t,x_e\}\bigr)_+,\qquad
  P(t)=A(t)+Kt .
\]
We have $P(a)\le P(b)$ by the hypothesis and $A(b)\ge0$.
Choose $t$ minimizing $P$ over $a$ and the values $y_e\in[a,b)$.
Let $z$ be the least $y_e$ strictly between $t$ and $b$, or $b$ if
there is none. Then $P(t)\le P(z)$, including when $z=b$.
For every pair counted at $t$ we have $y_e\ge z$, so its contribution
to $A$ drops by $w_e(z-t)$. The other contributions cannot increase.
Hence
\[
    (z-t)\sum_{x_e\le t<y_e}w_e\le A(t)-A(z)\le K(z-t),
\]
which proves \eqref{eq:cut-threshold}.

For the partition put
\[
 \Delta=\frac{D}{2h},\qquad \sigma=\frac{C}{|S|},\qquad
 V(H)=\sum_{u_e\in H}q_e+\sum_{v_e\in H}q_e .
\]
Thus $V$ counts both ends of each arc, $V(S)\le2C$, and
$\sigma+C\le2^h\sigma$ since $|S|+1\le2^h$.

Start with $U=S$. A part $U$ of diameter at most $D$ becomes a
block. Otherwise take $x,y\in U$ with $d(x,y)>D$. The two balls
in $U$ given by $d(x,v)\le D/2$ and $d(v,y)\le D/2$ are disjoint
by the triangle inequality. Choose the smaller one, breaking a tie
arbitrarily. For the first ball set $r(v)=d(x,v)$ and
$(A_e,B_e)=(u_e,v_e)$. For the second set $r(v)=d(v,y)$ and
$(A_e,B_e)=(v_e,u_e)$. With either convention the directed triangle
inequality gives
\[
                 w_e\bigl(r(B_e)-r(A_e)\bigr)_+\le q_e .
\]
Put $H(t)=\{v\in U\mid r(v)\le t\}$ and, for $0\le i\le h$, put
\[
                 f_i=\sigma+\sum_{A_e\in H(i\Delta)}q_e .
\]
Since $f_h\le\sigma+C\le2^hf_0$, some $i<h$ has
$f_{i+1}\le2f_i$. This argument also applies when $C=0$.

Apply \eqref{eq:cut-threshold} on $[i\Delta,(i+1)\Delta)$ to the
pairs $(r(A_e),r(B_e))$ with $A_e\in H((i+1)\Delta)$ and $B_e\in U$.
Their total weighted positive difference is at most
$f_{i+1}\le2f_i$. We obtain a threshold $t$ for which $H=H(t)$
satisfies
\[
       \sum_{\substack{A_e\in H\\B_e\in U\setminus H}}w_e
       \le\frac{2f_i}{\Delta}
       \le\frac{2}{\Delta}\bigl(\sigma+V(H)\bigr).
\]
Indeed every arc in this sum was included among the pairs, and
$H(i\Delta)\subseteq H$. The center belongs to $H$, and
$|H|\le |U|/2$ because $t\le h\Delta=D/2$.

Recurse on $H$ and $U\setminus H$. For the first ball put the
complement before $H$, and for the second put $H$ before the
complement. In either order the last sum counts exactly the
backward arcs between the two parts. Each backward arc is counted
at the unique split separating its endpoints.

There are at most $|S|-1$ splits. A given vertex belongs to the
chosen smaller side $H$ at most $h$ times, since each such choice
at least halves the size of its part. Thus each endpoint contributes
to at most $h$ of the volumes charged above. Summing gives
\[
 \Delta\sum_{e\ \mathrm{backward}}w_e
 \le 2\bigl((|S|-1)\sigma+hV(S)\bigr)
 \le 2(1+2h)C .
\]
Substituting $\Delta$ proves the lemma.
\end{proof}

\lean{\decl{Partition}{30}{Partition.threshold},
  \decl{Partition}{131}{Partition.ball\_cut},
  \decl{Partition}{208}{Partition.small\_split}}
\lean{\decl{Partition}{361}{Partition.ordered\_partition},
  \decl{Partition}{409}{Partition.weighted\_partition}}

Apply \lemref{lem:partition} with $w_e$ equal to the expected number
of traversals of $e$ by $R_X$, including the depot arcs. There are
only finitely many possible arcs. By linearity $C=\E d(R_X)\le1$,
and the backward weight is the expected number of strict decreases
in block index along the customer order. The depot arcs cannot count
as decreases. Since $h\le L+1\le2L$ and $1+2h\le5L$, we obtain
\[
 \E\bigl[\#\{\text{backward arcs of }R_X\}\bigr]
 \le\frac{4h(1+2h)}{D}
 \le\frac{40L^3}{10^8 u}\le\frac{L^5}{16}.
\]
Fix this partition for the rest of the proof. It depends only on the
distribution of the reference tour, so all blocks are fixed before
the sample is drawn.

\lean{\decl{WindowProduct}{642}{Model.reference\_mean},
  \decl{Partition}{621}{Partition.reference\_decreases},
  \decl{Ordered}{42}{Target.ordered}}

\subsection{Short windows with a cheap return}

Let $\mathcal W$ be the event that there is an ordered list of at
least $M/10000$ windows, each of exactly $100$ visits, with the
following properties.
\begin{itemize}
\item Their concatenation consists of distinct members of $X$.
The depot walk through this list in order has cost at most four.
\item Each window with first and last visits $x,y$ has span at
most $\tau$ and return distance $d(y,x)\le2D$.
\end{itemize}
For example, when $d(R_X)\le4$, the first property holds whenever
the concatenation is a subsequence of the customer order of $R_X$.

\begin{lemma}[Short windows]\label{lem:easy}
If $\Pr(\mathcal W)>\varepsilon$, there is a batch satisfying
\eqref{eq:batchcost}.
\end{lemma}
\begin{proof}
Use the fixed family of $|S|^2$ candidate sets
\[
       A_{xy}=\{v\in S\mid d(x,v)\le\tau,\ d(v,y)\le\tau\},
       \qquad x,y\in S .
\]
Every visit of a window from $x$ to $y$ belongs to $A_{xy}$ by
shortcutting its prefix and suffix. Thus these windows provide
disjoint sets of $100$ hits, even if their candidate sets overlap.
By \lemref{lem:packing}(ii) the simultaneous packing guarantee fails
with probability at most $2|S|^2s^{50}=\varepsilon\le1/16$.
Choose a sample in $\mathcal W$ where the guarantee holds.

Keep the first $m=\ceil{M/10000}$ windows of a witnessing list.
Their depot walk still costs at most four by shortcutting, and
$m\le M$ since $M\ge2$. At least $m/2$ windows receive disjoint
groups of $g$ customers each, chosen from the corresponding
candidate sets. Each group has mass at most $s$. Within a group,
the path from $v$ via $y$ and $x$ to $v'$ gives
\[
               d(v,v')\le\tau+2D+\tau=2(D+\tau).
\]
The entrance and exit legs cost at most $\tau$ each. By
\lemref{lem:replacement}(i) the resulting fixed batch $\ell$ has
\[
\begin{aligned}
 |\ell| &\ge mg/2\ge Mg/20000,\\
 C_o(\ell)&\le 4+m\bigl(2\tau s+(D+\tau)s^2\bigr)\\
           &\le 4+3\tau Ms+MDs^2\le7+MDs^2 .
\end{aligned}
\]
Here we used $s\le1$ and $\tau Ms\le1$. Multiplying by $k^2L$ and
substituting $D=10^8u/L$ gives \eqref{eq:batchcost}.
\end{proof}

\lean{\decl{WindowProduct}{256}{Model.easy\_uniform},
  \decl{WindowProduct}{417}{Model.easy\_batch},
  \decl{Geometry}{88}{Target.windows\_success}}

It remains to handle $\Pr(\mathcal W)\le\varepsilon\le1/16$.
We will use the absence of such windows on a suitable reference
sample to obtain a batch by rearranging parts of its tour.
\section{Paths through an ordered sequence of cells}\label{sec:tracks}

Fix the ordered partition of $S$ from \secref{sec:windows}. Few
backward arcs allow us to split the reference tour into a small
number of runs, each moving forward through the partition. If many
visits are concentrated in a few blocks, the diameter bound gives
the short returns needed for the window event $\mathcal W$. Otherwise
we will look for short returns along paths that switch between runs.

Write $X$ for the reference sample in $S$ and $R_X$ for the chosen
shortest tour of $X$ from the depot $o$, using the same tie-breaking
rule as in \secref{sec:windows}. The \emph{internal length} of a
list is the sum of the distances between successive terms, zero for
lists of length at most one.
Distances between terms always refer to the original directed metric.

\subsection{Fixed cells and regular samples}

A block is \emph{heavy} if its mass is at least $N$. There are at most
$M/N$ heavy blocks. For each remaining block $B$ let $p_{<B}$ be the
total mass of the nonheavy blocks strictly preceding it. Assign $B$
to cell
\[
                    c(B)=\floor{p_{<B}/N}.
\]
Write $C_h$ for the union of the blocks assigned index $h$, allowing
empty cells. This assignment is nondecreasing in block order and
never splits a block. If $B$ and $B'$ are the first and last blocks
of a nonempty $C_h$, then
\[
 p(C_h)=p_{<B'}-p_{<B}+p(B') < (h+1)N-hN+N=2N .
\]
In particular the bound holds even when some blocks have zero mass.
The cells depend only on the partition and the activation probabilities.

Let $m$ be the largest index of a nonempty cell, or zero if all
cells are empty. Since $mN\le M\le |S|\le n$ and $N\ge4000$, each nonempty
cell has index less than $n$. Put
\[
 R=\floor{m/N}+1,\qquad
 J_{a,j}=C_{aN+j}\qquad (0\le a<R,\ 0\le j<N).
\]
The $N$ cells at a fixed $a$ form a \emph{region}. This convention
pads the last region with empty cells as necessary. By the scale
bounds of \secref{sec:windows},
\begin{equation}\label{eq:board-bound}
                 RN^2\le mN+N^2\le M+N^2\le 2M .
\end{equation}

\lean{\decl{Cells}{169}{Target.cells},
  \decl{RegionCount}{35}{Target.region\_mass}}

\begin{lemma}[Regular samples]\label{lem:regular}
Call the first line of \eqref{eq:regular} \emph{regularity}.
Its probability is at least $5/8$. With probability at least $9/16$
both lines hold simultaneously.
\begin{equation}\label{eq:regular}
\begin{gathered}
  M/2\le |X|\le 2M,\qquad d(R_X)\le 4,\qquad
  \#\{\text{backward arcs of }R_X\}\le L^5,\\
  |X\cap C_h|\le 4N\quad\text{for every cell }C_h .
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
The sample count has mean $M$ and variance at most $M$. Leaving
the stated range requires a deviation of at least $M/2$, so the
failure probability is at most $4/M\le 1/16$. Here
$M\ge 2N^2\ge400$. The reference length has expectation at most
one, and the expected backward count is at most $L^5/16$. Markov's
inequality bounds the corresponding failure probabilities by $1/4$
and $1/16$. Thus the first line holds with probability at least $5/8$.

For each nonempty cell use the count tail from \secref{sec:pre} with
threshold $3N+N$. Its mass is at most $2N$, so the probability of
at least $4N$ hits is at most $(2/3)^N$. There are at most $n$
such cells. The uniform bound in \secref{sec:pre} gives
$n(2/3)^N\le 1/16$ since $n\le N^{100}$ and $N\ge4000$.
The union bound gives $5/8-1/16=9/16$.
\end{proof}

\lean{\decl{Reference}{29}{Target.Regular},
  \decl{Reference}{81}{Target.regular\_probability},
  \decl{Good}{24}{Target.Overflow},
  \decl{CellTail}{137}{CellTail.product\_cells}}

For the remainder of this section fix any sample satisfying both
lines of \eqref{eq:regular} for which $\mathcal W$ fails.
The conclusions below are deterministic under these hypotheses. The additional
probability estimate for the networks in \secref{sec:flow} can
therefore be applied to the same reference sample.

\subsection{From runs to tracks}

\paragraph{A window count.}
Consider $s_0$ lists of visits whose concatenation is a subsequence
of the customer order of $R_X$. Assume that $s_0N\le 2QM$ and that
every two terms $x,y$ of any one list satisfy $d(y,x)\le 2D$.
We claim that these lists together have fewer than $M/12$ terms.

Indeed, cut each list from its start into disjoint groups of $100$
consecutive terms. At most $99s_0$ terms remain. By shortcutting
$R_X$ to the concatenation, the sum of the internal lengths of the
groups is at most four. Discard groups of internal length greater
than $\tau$, losing at most $100(4/\tau)$ further terms. The bounds
$100000Q^2\le N$ and $100000N^2\le M\tau$ give
\[
 s_0\le \frac{2QM}{N}\le\frac{M}{50000},\qquad
 \frac{400}{\tau}\le\frac{M}{100},\qquad
 99s_0+\frac{400}{\tau}\le\frac{M}{20}.
\]
If there were initially at least $M/12$ terms, the number of
surviving groups would be at least
$(M/12-M/20)/100=M/3000$. Read just these groups in their original
order. They are disjoint windows on one shortcut of $R_X$, each of
internal length at most $\tau$ with return distance at most $2D$.
This implies $\mathcal W$, which requires only $M/10000$ windows.

\lean{\decl{HeavyBlocks}{20}{Target.segment\_slack},
  \decl{ShortReturn}{75}{Target.event\_of\_segments}}

\begin{lemma}[Tracks in a rectangular array]\label{lem:tracks}
Deleting the visits to heavy blocks gives a tour $R'_X$ of length at
most four with at least $3M/8$ customer visits. Its customer order has a
representation by lists $P_{i,a,j}$, indexed by
\[
       1\le i\le r,\qquad 0\le a<R,\qquad 0\le j<N,
       \qquad 1\le r\le Q.
\]
Reading the lists in lexicographic order of $(i,a,j)$ recovers the
customer order of $R'_X$.
For each $(a,j)$ the lists over $i$ contain exactly $X\cap J_{a,j}$,
without repetitions. Their total number of terms is at most $4N$.

For a fixed $(i,a)$ the concatenation of $P_{i,a,j}$ over $j$
is called a \emph{track}. Call a region \emph{short} if all its tracks
have internal length at most $\tau$. The total number of visits in the
other regions is at most $16N^2/\tau$.
\end{lemma}
\begin{proof}
Deleting customers cannot increase the backward count. Each new
backward arc replaces an interval containing a strict decrease of
block index, and the replaced intervals are disjoint in their edge
occurrences. Cutting a restricted customer list at every remaining
decrease gives at most $L^5+1\le Q=L^6$ nonempty runs of
nondecreasing block index.

First restrict to the visits in heavy blocks. Within each run the
visits to each block are contiguous. Taking these portions separately
gives at most $QM/N$ lists, with every ordered distance within any
list at most $D$. If there were at least $M/8$ heavy visits, the
window count would give a contradiction. Thus the complementary
restriction has at least $M/2-M/8=3M/8$ visits. Shortcutting the
depot tour to this restriction gives $d(R'_X)\le4$.

Number the nonempty runs of $R'_X$ chronologically by $i=1,\ldots,r$.
The cell indices within a run are nondecreasing. Let $P_{i,a,j}$ be
the visits of run $i$ in $J_{a,j}$ in their original order. These
lists give the claimed representation because each run meets a cell
in a single interval whenever it meets it at all. Every nonheavy
sampled customer is retained exactly once, so the bound per cell
follows from \eqref{eq:regular}. In particular a region has at most
$4N^2$ visits. We keep all $r$ labels in every region, even when a
run skips that entire region.

The internal edges of all the tracks are disjoint occurrences in
$R'_X$. Hence the sum of the internal track lengths over all $(i,a)$
is at most four. We discard a region from service if any track in
it has internal length greater than $\tau$. Every discarded region
contributes more than $\tau$ to this sum. If $v_a$ denotes the total
number of visits in region $a$, then
\begin{equation}\label{eq:long-loss}
 \sum_a v_a\ge\frac{3M}{8},\qquad
 \sum_{a\text{ discarded}}v_a
   \le \frac{4}{\tau}\,4N^2
   = \frac{16N^2}{\tau}\le\frac{M}{6250}.
\end{equation}
The last inequality uses $100000N^2\le M\tau$.
\end{proof}

\lean{\decl{Runs}{117}{Target.heavy\_segments},
  \decl{HeavyBlocks}{43}{Target.event\_of\_heavy},
  \decl{Good}{91}{Target.light\_runs}}
\lean{\decl{Tracks}{280}{Tracks.ordered\_runs},
  \decl{Matrix}{193}{Target.matrix},
  \decl{Loss}{44}{Target.visit\_total}}
\lean{\decl{Loss}{96}{Target.row\_budget},
  \decl{Loss}{111}{Target.long\_loss}}

\paragraph{Endpoint order.}
We need endpoints even for empty tracks and tracks in discarded
regions. Traverse the array in order of $(i,a)$, starting with the first customer of
$R'_X$ as the current point. For a nonempty track record its first
and last customers and update the current point to the last one.
For an empty track record the current point twice and leave it
unchanged. Denote the recorded pair by $(z^a_{i,0},z^a_{i,N})$.

The walk from $o$ through all recorded pairs in that order and back
to $o$ costs at most four. Indeed, the recorded sequence can be
obtained from $R'_X$ by shortcutting and repeating visits at zero
cost. Initial empty tracks use copies of the first customer, and a
singleton track supplies both its endpoints. For each fixed $a$ we
can shortcut once more to obtain
\begin{equation}\label{eq:region-ends}
 d\bigl(o, (z^a_{i,0},z^a_{i,N})_{i=1}^{r},o\bigr)\le4 ,
\end{equation}
where the pairs are read in increasing order of $i$ and $d$ of a
list denotes the sum of consecutive distances.
The same choice of endpoints works for every region.

\lean{\decl{Endpoints}{85}{Target.board\_endpoints}}

\subsection{Local reachability and long paths}

Fix a short region $a$ and suppress $a$ in the notation. Thus
$J_j=J_{a,j}$ locally, and $z_{i,0},z_{i,N}$ are the two recorded
endpoints of track $i$. Cell $j$ lies between boundaries $j$ and $j+1$.
If $P_{i,a,j}$ is nonempty, let $a_{i,j},b_{i,j}$ be its first and
last points, and set $z_{i,j+1}=b_{i,j}$. Otherwise set
$z_{i,j+1}=z_{i,j}$. This rule gives the recorded endpoint at boundary
$N$ even on an entirely empty track.

Within a cell write $a_i,b_i$ for the local endpoints when they
exist. The walk from $a_i$ to $b_i$ through the visit list in order
has cost at most $\tau$. For every term $x$ in that list,
\begin{equation}\label{eq:track-local}
       d(z_{i,j},x)\le\tau,\qquad d(a_i,x)\le\tau,\qquad
       d(x,b_i)\le\tau .
\end{equation}
Indeed, these are shortcuts of forward portions of the track.
Before its first nonempty visit the boundary point stays at the
track's first customer. Thereafter it is the last customer of the
preceding nonempty visit.

For $J=J_j$ define
\[
 U_i=\{v\in J\mid d(a_i,v)\le\tau,\ d(v,b_i)\le\tau\}
\]
when the visit is nonempty and set $U_i=\varnothing$ otherwise.
Put $U=\bigcup_i U_i$. Every sample point of $J$ lies in the set
of its own track by \eqref{eq:track-local}. In the digraph $G$ on
$U$, put an arc $x\to y$ whenever $d(x,y)\le\tau$. Write
$x\reach y$ for reflexive reachability in $G$. Call the cell
\emph{ordinary} if
\[
              x\reach y\quad\Longrightarrow\quad d(x,y)\le\eta
              \qquad (x,y\in U),
\]
and \emph{long} otherwise. This test refers to the whole graph on
$U$, including unsampled candidates.

\begin{lemma}[Long cells]\label{lem:long}
In a long cell there is a track $i$ with a nonempty visit and a list
of exactly $10Ng$ distinct customers of $U_i$ that can be served
in list order from $a_i$ to $b_i$ at cost at most $2\tau+\eta$.
Including the connection from $z_{i,j}$ gives a walk to $z_{i,j+1}$
of cost at most $4\eta$.
\end{lemma}
\begin{proof}
Choose a reachable pair at directed distance greater than $\eta$.
Erase loops from a witnessing walk until its vertices are distinct.
Each arc costs at most $\tau$, so the path has more than $N^2$ arcs,
as $\eta=N^2\tau$. Take the tails of its first $N^2$ arcs. These
are distinct and occur on a path of length at most $\eta$.
Every tail belongs to at least one $U_i$. Since
\[
                     r\,(10Ng)\le Q\,(10Ng)\le N^2 ,
\]
some $U_i$ contains at least $10Ng$ of them. Keep exactly that many
in path order and shortcut between consecutive retained customers.
The first can be reached from $a_i$ and the last can reach $b_i$ at
cost at most $\tau$ each. Finally,
$d(z_{i,j},a_i)\le\tau$ and $b_i=z_{i,j+1}$, so the full cost
is at most $3\tau+\eta\le4\eta$.
\end{proof}

\lean{\decl{Tracks}{708}{Tracks.long\_or\_short},
  \decl{TrackRegion}{139}{Target.track\_region}}

\paragraph{Allowed steps.}
An allowed step $i\to h$ in cell $j$ runs from $z_{i,j}$ to
$z_{h,j+1}$. Always allow $i\to i$, even on a skipped cell.
In an ordinary cell also allow $i\to h$ if the two visits are
nonempty and $a_i\reach b_h$. These are all the allowed steps.
In particular a long cell allows only identities, and the insertion
in \lemref{lem:long} uses one of them.

Without service, a step costs at most $\tau+\eta$. For a switch,
go first to $a_i$ and then directly to $b_h$, using ordinariness.
For an identity with a visit, the two corresponding connections
each cost at most $\tau$. A skipped identity costs zero. Thus every
allowed path through consecutive cells in the region, even one
changing tracks, has a walk without service of cost at most
\begin{equation}\label{eq:allowed-cost}
                        N(\tau+\eta)\le 2N\eta .
\end{equation}

\lean{\decl{Tracks}{522}{Tracks.Region.step\_cost},
  \decl{Tracks}{548}{Tracks.Region.path\_le}}

\subsection{Stable intervals and classes}

Regard the $r$ labels at each boundary as distinct, even when their
points coincide. Let $F_i(j)$ be the set of labels at boundary zero
from which label $i$ at boundary $j$ can be reached by allowed steps.
Let $H_i(j)$ be the set of labels at boundary $N$ reachable from that
same position. Each set contains $i$. The identity steps imply
\[
           F_i(j)\subseteq F_i(j+1),\qquad
           H_i(j+1)\subseteq H_i(j).
\]
A cell is a \emph{change cell} if either inclusion is strict for some
label. The other cells are \emph{stable}. On a maximal interval of
stable cells, the pair $(F_i,H_i)$ is constant at every boundary
of the interval, including both ends. Partition the labels into
classes by equality of this pair. A class of size $q$ is \emph{large}
if $q>1+4/D$ and \emph{small} if $q\le 1+4/D$.

\begin{lemma}[Stable classes]\label{lem:classes}
There are at most $2r(r-1)\le 2Q^2$ change cells per short region.
In a stable cell the following properties hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every permutation of the labels using only allowed steps
preserves each class.
\item If the cell is ordinary, the sets
$U_{\mathcal C}=\bigcup_{i\in\mathcal C}U_i$ are disjoint for
distinct classes $\mathcal C$. A sampled customer in $U_{\mathcal C}$
occurs on a track of $\mathcal C$.
\item If $i$ belongs to a large class and $x,y$ are visits of track
$i$ in this cell, then $d(y,x)\le2D$.
\end{enumerate}
\end{lemma}
\begin{proof}
Each of the $2r$ sets can change at most $r-1$ times by monotonicity
and the presence of its own label. This gives the change bound.
If $i\to h$ is allowed, then appending or prepending this step gives
\[
          F_i(j)\subseteq F_h(j+1),\qquad
          H_h(j+1)\subseteq H_i(j).
\]
In a stable cell we can replace $j+1$ by $j$ in both inclusions.
Chaining them around any cycle of a permutation forces equality
throughout the cycle. This proves (i).

If $v\in U_i\cap U_h$, the walks $a_i\to v\to b_h$ and
$a_h\to v\to b_i$ allow both switches in an ordinary cell.
The same inclusions give equality of the two pairs. This proves
disjointness in (ii). The assertion about samples follows because
each sample belongs to the set of its actual track.

For (iii), retain in \eqref{eq:region-ends} just the endpoint pairs
of the $q$ labels in the class of $i$, in chronological order.
The resulting walk still costs at most four. In particular this
bounds the sum of the $q-1$ distances from the end of one retained
track to the start of the next, even when some tracks are empty.
Since $(q-1)D>4$, some consecutive pair $h,\ell$ satisfies
\[
                           d(z_{h,N},z_{\ell,0})<D .
\]
At boundary $j+1$, equality of the classes gives
$h\in H_h(j+1)=H_i(j+1)$. Likewise
$\ell\in F_\ell(j)=F_i(j)$. To return from $y$ to $x$, go first to
$b_i=z_{i,j+1}$. Follow an allowed suffix to $z_{h,N}$, take the
short edge to $z_{\ell,0}$, and follow an allowed prefix to $z_{i,j}$.
Finally go to $x$. By \eqref{eq:track-local} and
\eqref{eq:allowed-cost} this gives
\[
              d(y,x)\le 2\tau+4N\eta+D\le 2D .
\]
Here $4N\eta+2\tau\le D$ by \secref{sec:windows}.
The prefix and suffix only witness an upper bound on distance, so
they may reuse edges of other walks.
\end{proof}

\lean{\decl{Tracks}{477}{Tracks.changes\_le},
  \decl{Tracks}{80}{Tracks.same\_on\_interval},
  \decl{Tracks}{485}{Tracks.perm\_same}}
\lean{\decl{Tracks}{153}{Tracks.disjoint\_class\_unions},
  \decl{LargeClass}{78}{Target.large\_class\_return}}

We leave change cells free of designated service. We keep their
allowed steps in the definitions of $F$ and $H$. There are at most
$2Q^2+1$ stable intervals in a short region. The visits in change
cells over all short regions number at most
\begin{equation}\label{eq:change-loss}
          R\,(2Q^2)\,4N\le\frac{16MQ^2}{N}\le\frac{M}{6250}
\end{equation}
by \eqref{eq:board-bound} and $100000Q^2\le N$.

\begin{lemma}[Visits on large classes]\label{lem:large-visits}
Over all short regions, at most $M/12$ sample visits lie on labels
of large classes in stable cells.
\end{lemma}
\begin{proof}
Make one list for each position $(i,a,j)$ of the array. Use
$P_{i,a,j}$ if region $a$ is short, its cell $j$ is stable, and
label $i$ belongs to a large class there. Use the empty list
elsewhere. This selection includes both ordinary and long stable
cells. Concatenating in array order gives a subsequence of $R'_X$
and hence of $R_X$. By \lemref{lem:classes}(iii) every pair of
terms of a single list has the required return bound.
The number of lists is $s_0=rRN$, so
$s_0N=rRN^2\le 2QM$ by \eqref{eq:board-bound}. The window count
therefore bounds the total number of terms by $M/12$.
\end{proof}

\lean{\decl{ManyLarge}{109}{Target.LargeVisits.few\_pieces},
  \decl{ManyLarge}{130}{Target.few\_large}}

In an ordinary stable cell we can now treat the small classes
separately. By \lemref{lem:classes}(ii) they have disjoint candidate
sets, while reachability can still be tested in the full graph $G$.
\section{Small classes and simultaneous capacities}\label{sec:flow}

\subsection{Integral routes and ranks}

Fix an ordinary stable cell $J=J_j$ in a short region, with
the notation of \secref{sec:tracks}.
We use the same network in two ways. Its optimum gives routes that
can exchange exits within a class. It also bounds how many customers
of each of several disjoint sets can occur in the original visits.
A small optimum will therefore impose strong restrictions on the
reference sample $X$.

Fix a small class $\cellset$ of $q\le 1+4/D$ tracks, including
any skipped labels in its size. Write $I_{\cellset}$ for its
labels with a nonempty visit and put
$U_{\cellset}=\bigcup_{i\in\cellset}U_i$. For $i\in I_{\cellset}$
both $a_i$ and $b_i$ belong to $U_i$ since $d(a_i,b_i)\le\tau$.
Compute reflexive reachability $u\reach v$ in the graph $G$ on
the full set $U$ of the cell, then restrict both arguments to
$U_{\cellset}$. Each reachable pair has distance at most $\eta$
because the cell is ordinary.

\paragraph{The network.}
Choose a fixed injective numbering $\nu$ of $U_{\cellset}$. Define
\[
 u\prec v
 \quad\Longleftrightarrow\quad
 u\reach v \quad\text{and}\quad
 \bigl(v\not\reach u \ \text{or}\ \nu(u)<\nu(v)\bigr).
\]
This order is irreflexive. If $u\prec v\prec w$, then $u\reach w$.
If also $w\reach u$, all three customers are mutually reachable,
so $\nu(u)<\nu(v)<\nu(w)$. Either way $u\prec w$. In particular,
two distinct customers comparable by reachability are comparable
under $\prec$, even if they lie in the same strongly connected
component.

For each $i\in I_{\cellset}$ introduce a source $s_i$ and a sink
$t_i$. All these nodes are distinct from one another and from the
customer nodes, including when $a_i=b_i$. Each $v\in U_{\cellset}$
has two nodes $v^-,v^+$ and two parallel arcs from $v^-$ to $v^+$.
One arc has capacity one and reward one. The other has unlimited
capacity and reward zero. The following arcs also have unlimited
capacity and reward zero.
\[
 \begin{array}{lll}
 s_i\to v^- &\text{if } a_i\reach v,
 & v^+\to t_h \quad\text{if } v\reach b_h,\\
 s_i\to t_h &\text{if } a_i\reach b_h,
 & u^+\to v^- \quad\text{if } u\prec v .
 \end{array}
\]
To see acyclicity, let $h(v)$ count the strict predecessors of $v$.
If $u\prec v$, every predecessor of $u$ precedes $v$, and $u$
itself is an additional predecessor. Give the sources level zero,
$v^-$ and $v^+$ levels $2h(v)+1$ and $2h(v)+2$, and all sinks
level $2|U_{\cellset}|+3$. Every arc increases the level strictly.

Send one unit from each source and require one unit at each sink.
All flows are nonnegative integers respecting the capacities.
For a function $\psi$ on the nodes and an arc $e$ from $x$ to $y$
write $\Delta_e\psi=\psi(y)-\psi(x)$. We use balance in the form
\begin{equation}\label{eq:flow-balance}
 \sum_e f_e\Delta_e\psi
   =\sum_{i\in I_{\cellset}}\bigl(\psi(t_i)-\psi(s_i)\bigr)
 \qquad\text{for every integer-valued }\psi .
\end{equation}
Grouping terms by node proves this from the usual equations.
Taking a single node's indicator recovers its equation.
The direct arcs $s_i\to t_i$ are present since $d(a_i,b_i)\le\tau$.
They give a feasible flow. The reward is an integer between zero
and $|U_{\cellset}|$, so a maximum $F_{\cellset}^*$ is attained.
A class with no visiting label has $U_{\cellset}=\varnothing$ and
value zero.
\lean{\decl{Decomposition}{490}{Ranks.Cell.increasing},
  \decl{Ranks}{240}{Ranks.Network.optimal\_exists}}

\begin{lemma}[Routes with labelled exits]\label{lem:network-paths}
An optimum gives a permutation $\pi$ of $\cellset$ and lists
$W_i$ of customers in $U_{\cellset}$, pairwise disjoint and
without repetitions, with $\sum_i |W_i|=F_{\cellset}^*$.
Skipped labels are fixed points with empty lists. For each
$i\in I_{\cellset}$, every earlier point of
\[
                   a_i,\ W_i,\ b_{\pi(i)}
\]
can reach every later point. In particular $i\to\pi(i)$ is an
allowed step. The total cost on tracks of $\cellset$, from
$z_{i,j}$ to $z_{\pi(i),j+1}$ via the indicated lists, is at most
$|I_{\cellset}|(\tau+\eta)+F_{\cellset}^*\eta$.
\end{lemma}
\begin{proof}
While a source remains, choose one and let $R$ be the set of nodes
reachable from it along arcs of positive remaining flow. In the
balance equation for the remaining sources and sinks, take
$\psi=\mathbf{1}_R$. The left side is nonnegative since no arc of
positive flow leaves $R$. The right side would be negative if $R$
contained no remaining sink. Choose a path to such a sink and
subtract one unit on the path. The strict increase in levels prevents
repeated arcs. Telescoping the changes in \eqref{eq:flow-balance}
removes exactly this source and this sink from the equation.

The terminal lists have the same size, so the procedure exhausts
both. Test the remaining balance with the level function. Its
difference on every arc is positive and the right side is zero.
Thus all remaining flow vanishes. The paths account for the full
flow and match the sources bijectively to the sinks.

On the path from $s_i$ to $t_{\pi(i)}$, list just the customers whose
rewarded arcs it uses. Unit capacity gives distinctness over all
lists. Project the two nodes of each customer to that customer and
the terminals to their indicated endpoints. Every arc projects to a
reachable pair. Transitivity gives the assertion for the lists even
after deleting all unrewarded occurrences. From $z_{i,j}$ it costs
at most $\tau$ to reach $a_i$, then at most $(|W_i|+1)\eta$ to
reach $b_{\pi(i)}=z_{\pi(i),j+1}$ through the list. Skipped tracks
stay in place at zero cost. Summation proves the bound.
\end{proof}
\lean{\decl{Decomposition}{323}{Ranks.Network.routing},
  \decl{Decomposition}{564}{Ranks.Cell.integral\_routes}}
\lean{\decl{RankGeometry}{171}{RankGeometry.Family.realize}}

\paragraph{The sample constraint.}
Fix the visiting status and endpoint pairs for the whole cell.
Say that these data \emph{represent} $X$ in $J$ if there are lists
$w_1,\ldots,w_r$ of points of $J$ satisfying the following conditions.
Together they cover $X\cap J$. Each skipped label has an empty list.
On each visiting label $i$ the walk from $a_i$ through $w_i$ to $b_i$
costs at most $\tau$. The lists may contain repetitions and unsampled
customers. By \lemref{lem:tracks} the actual visit lists cover every
hit. They satisfy the length test since each is a contiguous part
of a short track and repeating its endpoints costs zero.

\begin{lemma}[Integral ranks]\label{lem:rank}
For the fixed network and its original terminal pairs there are
an exceptional set $Z_{\cellset}\subseteq U_{\cellset}$ and a finite
family of disjoint bins $V_{\cellset,a}$ indexed by integer ranks
which partition $U_{\cellset}\setminus Z_{\cellset}$. Their integer
capacities satisfy
\begin{equation}\label{eq:capbudget}
 |Z_{\cellset}|+\sum_a c_{\cellset,a}\le F_{\cellset}^*,
 \qquad 0\le c_{\cellset,a}\le |I_{\cellset}|\le q .
\end{equation}
The same bins and capacities satisfy
\begin{equation}\label{eq:fit}
            |X\cap V_{\cellset,a}|\le c_{\cellset,a}
            \qquad\text{for every rank }a
\end{equation}
simultaneously for every represented sample $X$.
\end{lemma}
\begin{proof}
Fix an optimal flow $f$. For each arc $e$ of reward $w_e$ include
a forward residual arc of reward $w_e$ if increasing $f_e$ by one
is feasible for its capacity. Include a reverse residual arc of
reward $-w_e$ if $f_e>0$. Keep the identity of the original arc
in both cases.

Consider residual walks whose arc tails are distinct. The final
node may repeat an earlier node. Augmenting along such a walk adds
one to the original flow for each forward traversal and subtracts
one for each reverse traversal. An original arc occurs at most once
in each direction. If both directions occur their changes cancel.
Thus all capacities and nonnegativity are preserved. The reward
change is the sum of the residual rewards. The change in the left
side of \eqref{eq:flow-balance} is the final value of $\psi$ minus
its initial value. In particular every closed walk of this kind has
nonpositive reward by optimality.

For a node $x$ let $m(x)$ be the greatest reward of such a walk
starting at $x$, allowing the empty walk. After augmentation even
an open walk leaves at most one unit on each rewarded arc. Thus
the possible gains are integers bounded above by
$|U_{\cellset}|-F_{\cellset}^*$, so the maximum exists.
Put $\phi(x)=-m(x)$. For a residual arc
$x\to y$ of reward $w$, take a maximizing walk from $y$. If $x$
is absent from its tails, prepend the arc to get
$m(x)\ge w+m(y)$. Otherwise split the walk immediately before
the step with tail $x$. The arc followed by the prefix is a closed
walk with distinct tails, so its reward is nonpositive. The suffix
starts at $x$ and has reward at most $m(x)$. Adding again yields
\[
                   \phi(y)-\phi(x)\ge w .
\]
Thus the potentials are integral and nondecreasing on every
unlimited arc. They agree at both ends of a used unlimited arc,
by its reverse residual arc.

Write $\delta_v=\phi(v^+)-\phi(v^-)$ and
$z_v=\max\{0,1-\delta_v\}$. The unlimited parallel arc implies
$\delta_v\ge0$. For the rewarded arc at $v$ let $f_v$ denote
its flow. If $f_v=0$, the forward residual arc gives
$\delta_v\ge1$ and $z_v=0$. If $f_v=1$, the reverse residual
arc gives $\delta_v\le1$, so $\delta_v+z_v=1$.
Hence $f_v=f_v\delta_v+z_v$ in both cases. All unlimited arcs
contribute zero to $\sum_e f_e\Delta_e\phi$. Applying
\eqref{eq:flow-balance} gives the exact identity
\begin{equation}\label{eq:dual}
 F_{\cellset}^*
 =\sum_{i\in I_{\cellset}}\bigl(\phi(t_i)-\phi(s_i)\bigr)
   +\sum_{v\in U_{\cellset}} z_v .
\end{equation}
Each terminal difference is nonnegative by the direct arc
$s_i\to t_i$. We use these original pairs even when the optimal
flow sends the path from $s_i$ to a different sink.

Take $Z_{\cellset}=\{v\in U_{\cellset}\mid z_v>0\}$ and define
\[
 \begin{aligned}
 V_{\cellset,a}
   &=\{v\in U_{\cellset}\setminus Z_{\cellset}\mid\phi(v^+)=a\},\\
 c_{\cellset,a}
   &=|\{i\in I_{\cellset}\mid\phi(s_i)<a\le\phi(t_i)\}| .
 \end{aligned}
\]
Use the finite union of all customer ranks and all integer levels
in the terminal intervals. Outside this union both the bins and
the capacities vanish. Every label contributes to exactly
$\phi(t_i)-\phi(s_i)$ capacities, counting levels with empty bins.
Since each exceptional customer contributes at least one to the
last sum in \eqref{eq:dual}, this proves \eqref{eq:capbudget}.

Fix any represented $X$ and witnessing lists $w_i$. For each
visiting label $i$, every earlier point of $(a_i,w_i,b_i)$ has
distance at most $\tau$ to every later point, by nonnegativity
and the triangle inequality. Thus every term of $w_i$ belongs
to $U_i$, and each ordered pair gives a short arc in $G$.
By coverage and \lemref{lem:classes}(ii), every point of
$X\cap U_{\cellset}$ occurs in some $w_i$ with $i\in I_{\cellset}$.

Fix a rank $a$. Assign each $v\in X\cap V_{\cellset,a}$ to one
such label $i$. The entrance and exit arcs of this label and
$z_v=0$ give
\[
       \phi(s_i)\le\phi(v^-)<\phi(v^+)=a\le\phi(t_i).
\]
Thus $i$ is counted by $c_{\cellset,a}$. Two distinct customers
assigned to the same label occur in the same list and hence are
comparable by reachability. Name them $u,v$ so that $u\prec v$,
even if the numbering reverses their order in the list. The arc
$u^+\to v^-$ gives $\phi(u^+)\le\phi(v^-)<\phi(v^+)$, contradicting
their common rank. The assignment is therefore injective, proving
\eqref{eq:fit} even if a customer occurs several times in the lists.
\end{proof}
\lean{\decl{Ranks}{357}{Ranks.Network.potentials},
  \decl{Ranks}{437}{Ranks.Network.dual}}
\lean{\decl{Ranks}{570}{Ranks.Network.capacity\_sum},
  \decl{Ranks}{699}{Ranks.Network.fit}}
\lean{\decl{Ranks}{746}{Ranks.Network.integral\_ranks},
  \decl{RankGeometry}{110}{RankGeometry.Family.visits}}

\paragraph{Pooling the small classes.}
Choose any collection of small classes and let $S_*$ consist of
exactly one representative from each of them. Write $\cellset(i)$
for the class of $i$ and put
\[
 F^*=\sum_{i\in S_*}F_{\cellset(i)}^*,
 \qquad U_*=\bigcup_{i\in S_*} U_{\cellset(i)},
 \qquad Z=\bigcup_{i\in S_*} Z_{\cellset(i)} .
\]
Call the selection \emph{rich} if $F^*\ge10Ng$ and \emph{poor}
otherwise. When applied to the cell itself, these terms refer to
the selection of all its small classes.

Index the pooled bins by $\alpha=(i,a)$ with $i\in S_*$, setting
$V_\alpha=V_{\cellset(i),a}$ and $c_\alpha=c_{\cellset(i),a}$.
Within a class the rank bins and its exceptional set are disjoint.
Across classes this follows from disjointness of the class unions.
Consequently $Z$ and the bins partition $U_*$. Summing the budgets
and retaining each separate constraint gives
\begin{equation}\label{eq:joint}
 |Z|+\sum_\alpha c_\alpha\le F^*,
 \qquad 0\le c_\alpha\le \floor{1+4/D},
 \qquad |X\cap V_\alpha|\le c_\alpha .
\end{equation}
For the actual visits, $|X\cap U_*|$ equals the number of visits
on selected classes. Indeed every such visit lies in $X\cap U_*$,
every point of $X\cap U_*$ occurs on a selected class by
\lemref{lem:classes}(ii), and \lemref{lem:tracks} gives distinctness.

For fixed $J$ and $\tau$, the list of $r$ endpoint pairs with
blanks for skipped labels determines $U$, $G$ and the tests for
representation. The class relation and $S_*$ then determine the
selected class unions. For any fixed such data, choose the
numberings, optimal flows and potentials once. The last inequality
of \eqref{eq:joint} holds simultaneously for every sample they
represent. Thus we can bound the probability of representation
with many hits in $U_*$ without conditioning on the choice of visits.
\lean{\decl{RankBins}{133}{RankGeometry.Family.certified\_exists},
  \decl{RankBins}{166}{RankGeometry.Family.pooled}}

\subsection{Uniform occupancy for the small classes}

The endpoints and the classes can depend on the entire reference
sample $X$. We first bound the probability of two simultaneous
requirements for fixed data. All bins must respect their capacities,
and their union with the exceptional set must contain many hits.
The first requirement is unlikely when many bins have substantial
mass. When few do, the second requirement forces an unlikely
concentration of hits elsewhere.

\begin{lemma}[Uniform occupancy]\label{lem:occupancy}
Fix $S$, the catalogue of cells $C_h$ and $\tau$ before drawing $X$.
With probability at least $1-2^{-2^{\ell-1}}$, where
$\ell=\floor{L/400}$, the following holds simultaneously for all
ordinary stable cells with $r\le Q$ labels, all choices of
representatives $S_*$ of distinct small classes and all ordered
lists of visits $w_1,\ldots,w_r$ satisfying the following conditions.
The lists cover $X\cap J$ and use only points of $X\cap J$.
Skipped labels have empty lists. On every visiting label $i$ the
walk from $a_i$ through $w_i$ to $b_i$ has length at most $\tau$.
No customer occurs twice among the lists of the selected classes.
With $F^*$ summed over just these classes, we have
\[
 F^*<10Ng
 \quad\Longrightarrow\quad
 \sum_{i\in S_*}\ \sum_{j\in\cellset(i)}|w_j|
 \le \floor{N/100}.
\]
In particular the probability of any violation is at most $1/16$.
\end{lemma}

\begin{proof}
\emph{The numerical scales.}
Write $u=u(g)=1+\floor{\log_2 g}$ and set
\[
  W=2^\ell,\qquad C=\floor{1+4/D},\qquad
  \rho=\frac1{10^7g},\qquad q_0=\frac{\rho}{10}.
\]
Since $L=\floor{\log_2 n}\ge819200$ and $n\le N^{100}$,
\[
  \ell\ge2048,\qquad
  2^{400\ell}\le n<2^{400(\ell+1)},\qquad
  L\le512\ell,\qquad W^4\le N.
\]
For the last inequality, $(W^4)^{100}=2^{400\ell}\le n\le N^{100}$.

We need the bound
\begin{equation}\label{eq:occ-block}
                     (10^8g)^{C+1}\le W .
\end{equation}
For any integer $a\ge512$,
\begin{equation}\label{eq:occ-growth}
                     16(4096a)^{12}\le2^a .
\end{equation}
Indeed the left side starts at $2^{256}$ and increases by a factor
at most $(33/32)^{12}<2$ at each step. Taking
$a=\floor{\ell/4}$ gives $g\le L^{12}\le2^a$, since
$512\ell\le4096a$. In particular both $g$ and $L$ are at most $2^\ell$.
Thus
\[
 (10^7g)^3L\le 2^{3(24+\ell)+\ell}
 \le 2^{400\ell}\le n\le T^3L .
\]
It follows that $k\ge T\ge10^7g$, so every $v\in S$ satisfies
$p_v\le1/k\le\rho$. Restriction to $S$ retains these marginals
and independence on disjoint subsets, as it simply reads the
corresponding coordinates of the original experiment.

To prove \eqref{eq:occ-block}, put $h=\min\{u,a\}$. The bounds
$g\le2^u$ and $g\le2^a$ give $10^8g\le2^{27+h}$.
Now $C\ge1$, $10^8u(C-1)\le4L$ since $D=10^8u/L$,
and $27+h\le56u$ since $u\ge1$. Thus
\[
 \begin{aligned}
  (27+h)(C+1)&=2(27+h)+(27+h)(C-1)\\
              &\le 54+\ell/2+224L/10^8\le \ell ,
 \end{aligned}
\]
using $h\le\ell/4$, $L\le512\ell$ and $\ell\ge2048$.
This proves \eqref{eq:occ-block}. In particular $C\le\ell\le W$.
Since $W\ge10000$ and $W^4\le N$, it follows that
\[
  W\le\floor{N/2000},\qquad
  W^2 C\le\floor{N/200}.
\]
For the thresholds
$h_0=\floor{N/10000}$, $h_1=\floor{N/1000}$ and
$h_2=\floor{N/100}$ this gives
\begin{equation}\label{eq:occ-cut}
       h_0+1+W\le h_1,\qquad 2h_1+W^2 C\le h_2 .
\end{equation}
The first inequality uses $N/10000+1+N/2000\le N/1000$,
and the second follows by bounding the integer left side by
$7N/1000$.
\lean{\decl{Parameters}{94}{Target.Input.occupancy},
  \decl{Parameters}{141}{Target.Input.atom}}

\emph{Two estimates for independent hits.}
For a fixed set $A\subseteq S$ (local notation in this proof) put
$H(A)=|X\cap A|$ and $\mu(A)=\sum_{v\in A}p_v$.
Independence, $(1-p_v)(1+p_v)\le1$ and expansion of the product give
\[
  \Pr(H(A)=0)=\prod_{v\in A}(1-p_v)
   \le\frac1{\prod_{v\in A}(1+p_v)}
   \le\frac1{1+\mu(A)} .
\]
In particular any set of mass at least $\rho$ receives a hit
with probability at least $\rho/(1+\rho)\ge q_0$.

For an upper tail we use
\[
  2^{h_1}\Pr(H(A)\ge h_1)
  \le\E\,2^{H(A)}=\prod_{v\in A}(1+p_v).
\]
If $4\mu(A)\le h_0$, split $A$ greedily into sets of mass
between $1/4$ and $1/2$ and a remainder of mass less than $1/4$.
Each time the available mass is at least $1/4$, stop when the
running sum first reaches $1/4$. The last atom adds at most
$\rho\le1/4$, and there are at most $h_0$ such sets. On each
piece $P$, including the remainder, the product is at most two.
Indeed, the union bound gives
$1/2\le1-\mu(P)\le\prod_{v\in P}(1-p_v)$, and multiplication
by $\prod_{v\in P}(1+p_v)$ gives at most one.
Consequently \eqref{eq:occ-cut} yields
\begin{equation}\label{eq:occ-tail}
  4\mu(A)\le h_0\quad\Longrightarrow\quad
  \Pr(H(A)\ge h_1)\le2^{h_0+1-h_1}\le2^{-W}.
\end{equation}
\lean{\decl{Occupancy}{208}{Occupancy.Law.one\_hit},
  \decl{Occupancy}{326}{Occupancy.Law.light\_tail}}

\emph{One poor configuration.}
Fix the geometric data of an ordinary stable cell and the selection
$S_*$, with $F^*<10Ng$. Fix a certificate from \eqref{eq:joint}
before sampling. In particular
\[
 U_*=Z\cup\bigcup_\alpha V_\alpha,\qquad
 |Z|+\sum_\alpha c_\alpha\le F^*<10Ng,\qquad
 0\le c_\alpha\le C .
\]
The bins $V_\alpha$ are pairwise disjoint. Every represented sample
with $H(U_*)>h_2$ satisfies the joint event
\begin{equation}\label{eq:occ-event}
  H(V_\alpha)\le c_\alpha\ \text{for every }\alpha,
  \qquad H(Z)+\sum_\alpha H(V_\alpha)>h_2 .
\end{equation}
Here we used the upper bound on hits of a union, so no independence
between $Z$ and the bins is needed. We estimate \eqref{eq:occ-event}
under the original product law.

A bin of capacity zero contributes no hits when the capacities hold.
Among positive capacities call a bin light if
$\mu(V_\alpha)<10\rho c_\alpha$. Let $A$ be the union of these
light bins. For $P=A$ or $P=Z$ we have
\[
  4\mu(P)\le 4\cdot10\rho
     \Bigl(|Z|+\sum_\alpha c_\alpha\Bigr)
  \le N/25000\le h_0 .
\]
For $Z$ this uses $p_v\le\rho$, and the last inequality follows
from $N\ge10000$ and $\floor{x}\ge x/2$ for $x\ge1$.

Consider any remaining bin of capacity $c\ge1$. Its mass is at
least $10\rho c\ge2(c+1)\rho$. Extract $c+1$ disjoint sets by
taking customers up to the first crossing of $\rho$ each time.
Each extracted mass belongs to $[\rho,2\rho]$, so after $j\le c$
extractions at least $2(c+1-j)\rho$ remains. One hit in each set
forces overflow. Independence of the sets and \eqref{eq:occ-block}
give
\begin{equation}\label{eq:overflow}
    \Pr(H(V_\alpha)\ge c+1)\ge q_0^{c+1}\ge 1/W .
\end{equation}

If there are at least $W^2$ such bins, their overflow tests are
independent, since they read disjoint sets of coordinates.
The probability that all capacities hold is at most
\[
       (1-1/W)^{W^2}\le2^{-W}.
\]
Indeed $(1-1/W)^W\le(1+1/W)^{-W}\le1/2$ by the binomial
expansion. Otherwise these bins contribute at most $W^2 C$ hits
when the capacities hold. By disjointness the light bins contribute
exactly $H(A)$. Thus \eqref{eq:occ-cut} forces $H(A)\ge h_1$ or
$H(Z)\ge h_1$ on \eqref{eq:occ-event}. Applying \eqref{eq:occ-tail}
twice bounds this case by $2\cdot2^{-W}$. In all cases the sum
of the three bounds, $3\cdot2^{-W}$, suffices for the probability
that the fixed data represent $X$ and $H(U_*)>h_2$.
\lean{\decl{Occupancy}{426}{Occupancy.Law.joint\_bound},
  \decl{RankBins}{232}{RankGeometry.Family.poor\_cell}}

\emph{Coding and collisions.}
Number the original vertices from $1$ through $n$. By the cell
construction each nonempty cell has index in $\{0,\ldots,n-1\}$.
Use these $n$ indices, filling spare positions with empty sets.
An empty cell can never give excess hits. A record stores
the index of $J$, the length $r\in\{0,\ldots,Q\}$, then $Q$ entrance
fields and $Q$ exit fields from $\{0,\ldots,n\}$. A visiting label
stores the numbers of $a_i,b_i$. A skipped label stores two zeros.
All positions beyond $r$ are zero, and the length distinguishes these
positions from genuine skipped labels. Store the class equivalence
relation in a $Q$ by $Q$ bit matrix, and mark the labels in $S_*$
by $Q$ more bits, again padding by zeros. This gives at most
\[
         K=n(Q+1)(n+1)^{2Q}2^{Q^2+Q}
\]
codes, including invalid choices. Each fixed-length array is a word
in the indicated base. Combining a field $x$ with a field
$0\le y<m$ by $mx+y$ allows recovery by division and remainder.
Thus the index in this count determines all fields. In particular
the count allows every ordered sequence of endpoint pairs and skips
of every length up to $Q$, including repeated endpoint pairs.

We explain why these records suffice for \emph{all} visit lists,
including choices made after seeing $X$. For any code $\xi$ arising
from an ordinary stable cell, let $\mathcal L_\xi$ consist of the
tuples $(w_1,\ldots,w_r)$ of finite lists of customers of the
recorded cell $J$, with empty lists for skipped labels and
$d(a_i,w_i,b_i)\le\tau$ for every visiting label $i$. Here
$d(a_i,w_i,b_i)$ is the length through the list in its given order.
There is no restriction on the number or order of terms other than
these tests. In particular the lists in $\mathcal L_\xi$ may include
repetitions and unsampled customers. Write $V(w_i)$ for the set of
terms of $w_i$. By the definition of representation in the preceding
subsection, the event estimated for one poor configuration is exactly
\[
 E_\xi=\left\{H(U_*)>h_2\right\}\ \cap\
       \left\{\exists\,w\in\mathcal L_\xi\quad
             X\cap J\subseteq\bigcup_{i=1}^r V(w_i)\right\}.
\]

Many different track histories can have the same code. They give
the same $\mathcal L_\xi$ because no length test uses an endpoint
of a skipped label or a point outside the cell. They give the same
$U_i$ because its membership test uses only $J$, visiting status,
the recorded pair and the fixed threshold $\tau$. The matrix and
marks then determine $U_*$. Consequently the entire event $E_\xi$
is identical for all such histories.

For each code that occurs among poor configurations choose one
such configuration and its certificate before drawing $X$. By
\eqref{eq:joint} the certificate applies whenever \emph{some}
tuple in $\mathcal L_\xi$ witnesses representation. Hence the
bound $3\cdot2^{-W}$ covers $E_\xi$ in full, even if other histories
would give different certificates. This accounts for the existential
choice of the lists inside a single event for each code. Codes with
no poor configuration contribute the empty event.
\lean{\decl{Encoding}{206}{Encoding.collision},
  \decl{Encoding}{243}{Encoding.bucket\_bound}}

\emph{The union bound.}
Set $x=512\ell$. Then $n+1\le2^{400(\ell+1)}\le2^x$,
$Q=L^6\le x^6$ and $Q+1\le2^Q$. Hence
\[
 \log_2(3K)\le x+Q+2xQ+Q^2+Q+2
   \le8x^{12}\le W/2 ,
\]
since $xQ,Q^2\le x^{12}$ and \eqref{eq:occ-growth} at $a=\ell$
gives $16x^{12}\le2^\ell$.
The probability of any represented poor configuration with
$H(U_*)>h_2$ is at most
$3K\,2^{-W}\le2^{-W/2}=2^{-2^{\ell-1}}\le1/16$.
This union bound permits the reference tour, the track history
and the choice of representatives all to depend on $X$.
\lean{\decl{Occupancy}{802}{Occupancy.Coding.size},
  \decl{Encoding}{305}{Encoding.dyadic}}

\emph{From hits to visits.}
Fix $X$ outside the union, any poor configuration with code $\xi$
and any tuple satisfying the hypotheses of the lemma. Its lists
witness representation because they belong to $\mathcal L_\xi$
and cover $X\cap J$. Thus $H(U_*)\le h_2$ since $E_\xi$ fails.
For any occurrence $v$ on a label $i$ of a selected class,
the triangle inequality along the visit gives
$d(a_i,v)\le\tau$ and $d(v,b_i)\le\tau$.
Thus $v\in X\cap U_i\subseteq X\cap U_*$. Distinctness of the
selected occurrences bounds their total number by $H(U_*)$.
This proves the simultaneous visit bound. In particular, choosing
one representative of every small class counts all small-class
visits in a poor cell. The required distinctness holds for disjoint
portions of the reference tour.
\end{proof}
\lean{\decl{Encoding}{455}{Encoding.Visits.selected\_le},
  \decl{Encoding}{480}{Encoding.visits\_batch}}

Call a sample \emph{good} if it is regular, no cell has more than
$4N$ hits, and the simultaneous visit bound of \lemref{lem:occupancy}
holds. By \lemref{lem:regular} the first two conditions together
have probability at least $9/16$. Subtracting the failure probability
for the small classes gives
\begin{equation}\label{eq:good-probability}
                    \Pr(X\text{ is good})\ge 5/8-1/16-1/16=1/2 .
\end{equation}
All tests concern the same sample. This subtraction uses no
independence between them.
\lean{\decl{Good}{32}{Target.Good},
  \decl{Good}{27}{Target.Excess},
  \decl{Good}{38}{Target.good\_probability},
  \decl{Good}{64}{Target.Good.occupancy}}
\section{Restoring the original exits}\label{sec:reset}

A path that enters a region on track $i$ must leave it at the exit of
track $i$. The local permutations need not have this property when
composed. We first restore the labels, allowing several paths to use
the same transition. We then assign the service list of each retained
transition to just one of the paths using it.

\subsection{A sequence of permutations}

Let $I$ be a finite set of $q$ labels. At step $j$, for $0\le j<m$,
a path at $x\in I$ may stay at $x$ or follow a prescribed permutation
$\pi_j$ to $\pi_j(x)$. The latter choice is available even at a fixed
point. The mark $(j,x)$ has weight $w_{j,x}\ge0$. It may be used once
if some path traverses $x\to\pi_j(x)$ at step $j$. There is no limit
on unmarked uses of a transition. Write
\[
  W=\sum_{j=0}^{m-1}\sum_{x\in I}w_{j,x},
  \qquad w=\max_{0\le j<m}\sum_{x\in I}w_{j,x},
\]
with $w=0$ for an empty sequence.

\begin{lemma}[Restoring a sequence of permutations]\label{lem:reset}
There is one path for each $i\in I$, starting at $i$ at time zero
and ending at $i$ at time $m$, with marks of total weight at least
\[
                            W/2-10^q w .
\]
\end{lemma}
\begin{proof}
We prove the statement with $w$ replaced by any common upper bound
$b\ge0$ on the weight of a step. Nonnegativity makes the same bound
valid on any subset of labels. Call a family of paths \emph{restored}
if each path ends at its own starting label. For an interval of weight
$U$, an error bound $e$ means that restored paths can retain weight at
least $U/2-e$. Error bounds add under concatenation. They also add
when we solve two disjoint invariant sets of labels in parallel,
since the two sets of possible marks are disjoint.

We induct on $q$. With zero labels the assertion is vacuous, and
with one label we can take every mark. Assume $q\ge2$. An interval is
\emph{complete} if every starting label can reach every ending label
using the permitted choices on that interval.

\paragraph{Pairing complete intervals.}
Two consecutive nonempty complete intervals together admit error
zero. On the heavier interval follow every prescribed permutation
and use every mark. Write $\sigma$ for the resulting composition.
If this interval comes first, use the other interval to go from
$\sigma(i)$ back to $i$ for each $i$. If it comes second, use the
first interval to go from $i$ to $\sigma^{-1}(i)$. Completeness
supplies each connecting path separately. We leave all connecting
paths unmarked, so any overlaps are harmless. The paths enter the
heavier interval at distinct labels and remain at distinct labels
after each of its steps. Thus they use every mark there exactly once
and earn at least half the weight of the pair.
Figure~\ref{fig:reset} illustrates the first case.

\paragraph{Incomplete intervals.}
Suppose some label $x$ cannot reach $y$ through the interval.
We track a nonempty set $S$, initially $\{x\}$, such that no label
in $S$ can reach $y$ through the remaining steps. In particular
$y\notin S$, since a path can always stay at $y$. For $a=|S|$ put
\[
       E_q(a)=\frac{10^q-10^a+12\cdot10^{q-a}}{6}.
\]
We claim that the remaining interval admits error $E_q(a)b$.
We prove the claim by induction on its length.

Take the longest initial run of steps whose permutations preserve
$S$, possibly an empty run. They also preserve $I\setminus S$.
Both sets are nonempty and have fewer than $q$ labels. Applying the
induction on $q$ to them separately gives error at most
$(10^a+10^{q-a})b$ on this run.
If the run exhausts the interval, this suffices because
$10^q\ge10\cdot10^a$ implies $E_q(a)\ge10^a+10^{q-a}$.

Otherwise the next permutation $\pi$ sends some $u\in S$ to a label
$v\notin S$. At this step let all paths stay in place and use no
marks. This costs at most $b$ in error. For the suffix replace $S$ by
$S\cup\{v\}$. Every old label could have stayed in place through the
run and the discarded step. Also $u$ could have stayed through the
run and then moved to $v$. Thus a route from any label of
the enlarged set to $y$ in the suffix would violate the invariant.
This test concerns all possible routes, independently of the paths
chosen to earn rewards. Adding just one label gives
\[
 E_q(a)-E_q(a+1)
 =\tfrac32\,10^a+18\cdot10^{q-a-1}
 \ \ge\ 10^a+10^{q-a}+1 .
\]
The decrease covers the run and the discarded step. Applying the
length induction to the suffix proves the claim. In particular an
incomplete interval admits error at most
\[
  E_q(1)b=\frac{22\cdot10^{q-1}-10}{6}\,b
          \le \frac{10^q-1}{2}\,b .
\]
The same upper bound holds for the empty interval.

\paragraph{Finishing the induction.}
Whenever the remaining sequence is nonempty and complete, take its
shortest nonempty complete prefix. Repeat on the suffix. Pair the
prefixes in order. Each pair contributes zero error.
If one prefix is left unpaired, omit its final step by staying in
place. What precedes this step in the prefix is incomplete or empty
by minimality. The final suffix is also incomplete or empty. Thus
the total error is at most
\[
       2\cdot\frac{10^q-1}{2}\,b+b=10^q b .
\]
This closes the induction. Taking $b=w$ proves the lemma.
\end{proof}
\lean{\decl{Reset}{496}{Reset.restoration\_fintype}}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.73cm,>=Stealth,
 earnpath/.style={sea,line width=1.1pt,->},
 bridge/.style={ink!80,densely dashed,line width=.8pt,->}]
\fill[pale,rounded corners=3pt] (-.65,-.46) rectangle (4.15,2.48);
\fill[fill=shade,rounded corners=3pt] (4.4,-.46) rectangle (9.65,2.48);
\node[font=\small\sffamily,sea] at (1.9,3){Retained interval};
\node[font=\small\sffamily,ink] at (6.9,3){Restoring interval};
\foreach \i/\j/\k in {2/1/1,1/0/2,0/2/0}{
 \draw[earnpath] (0,\i)--(3.8,\j);
 \draw[bridge] (3.8,\j)--(6.55,\k)--(9,\i);
}
\foreach \h/\idx in {2/1,1/2,0/3}{
 \node[left=2pt,font=\small] at (0,\h){$\idx$};
 \node[right=2pt,font=\small] at (9,\h){$\idx$};
 \foreach \x in {0,3.8,6.55,9}\fill[ink] (\x,\h) circle(1.7pt);
}
\end{tikzpicture}
\caption{The heavier interval comes first. Solid lines retain all
its marks. Dashed lines return each path to its own label. Each
line represents a subpath.}
\label{fig:reset}
\end{figure}

\subsection{Restoration within one region}

Return to the $r\le Q$ tracks and $N$ cells of a region. Step $j$
crosses cell $j$ from boundary $j$ to boundary $j+1$. The classes
in a stable cell are defined by equality of $(F_i(j),H_i(j))$ as in
\secref{sec:tracks}. Recall that a class of size $q$ is large when
$q>1+4/D$, and small otherwise. We use the bound $10^q\le P_*$
for $q\le 1+4/D$ from \secref{sec:windows}.

\begin{lemma}[Restoration by stable intervals]\label{lem:sparsereset}
Suppose every stable cell has a prescribed permutation preserving
each class and fixing every label in a large class. Suppose the
weight of any step is at most $b$ and that of each change cell is
zero. If $W$ is the total weight in the region, restored paths can
retain weight at least
\[
                  W/2-(2Q^2+1)QP_* b .
\]
\end{lemma}
\begin{proof}
There are at most $2Q^2$ change cells by \lemref{lem:classes}.
Cutting at them leaves at most $2Q^2+1$ runs of stable cells.
Throughout each run both $F_i$ and $H_i$ stay constant for every
$i$. Hence one partition works for the whole run. Keep each small
class intact and split every large class into singletons. Each
resulting block is invariant under every permutation of the run,
and its size $q$ satisfies $10^q\le P_*$, including when $q=1$.

Apply \lemref{lem:reset} on each block with the common bound $b$.
The errors add to at most $rP_*b$ per run because the blocks are
disjoint and nonempty. Take unmarked stays on change cells. These
steps contribute zero error. The runs need not have the same
partition, since their paths all return to their own labels before
the next change. Concatenating proves the bound.
\end{proof}
\lean{\decl{SparseReset}{196}{SparseReset.restore}}

\subsection{Assigning customers to the restored paths}

A local layer in cell $j$ prescribes a permutation $\pi_j$ and,
for every source label $x$, an ordered list $C_{j,x}$ of customers
of that cell. These lists have no repeated customer within or
between lists. Their lengths are the mark weights. On the step from
$z_{x,j}$ to $z_{\pi_j(x),j+1}$ any sublist of $u$ customers in the
prescribed order can be visited at cost at most $(4+u)\eta$. This
includes the empty sublist. A stay goes from $z_{x,j}$ to
$z_{x,j+1}$ with no service at cost at most $4\eta$. Thus staying
at a label can still entail travel between boundary points.

\begin{lemma}[Fixed lists for a region]\label{lem:regionreset}
Select $f$ stable cells. In each, suppose we have a local layer as
above whose permutation preserves every class and fixes the labels
of every large class, with $10Ng$ customers in total. Assume distinct
cells have disjoint customer sets. Then we can fix one service list
per track before activation, with no repeated customer anywhere.
The total number $y$ of designated customers satisfies
\[
  \frac{f(10Ng)}{2}-(2Q^2+1)QP_*(10Ng)
      \ \le\ y\ \le\ f(10Ng).
\]
For any activation set, let $t$ count the active customers on the
list for track $i$. They can be visited in their fixed order from
$z_{i,0}$ to $z_{i,N}$ at cost at most $(4N+t)\eta$.
\end{lemma}
\begin{proof}
Give every unselected cell the identity permutation with empty
lists. This is feasible because an identity step between successive
boundaries costs at most $\tau+\eta\le2\eta$, and a skipped cell
copies its boundary point. All change cells are unselected.
Apply \lemref{lem:sparsereset} with $b=10Ng$ and $W=f(10Ng)$.
Fix the paths and marks given by the lemma.

Let $a_j(i)$ be the label of path $i$ at boundary $j$. For each
mark $(j,x)$ choose one witnessing path $i$, so
\[
             a_j(i)=x,\qquad a_{j+1}(i)=\pi_j(x).
\]
Give that path the whole list $C_{j,x}$ at this step. Different
marks in a cell have different source labels and hence different
witnesses. All other paths at this step get empty lists, even if
they use the same transition as a witness. This rule also applies
when $\pi_j(x)=x$. Each mark contributes its weight exactly once.
Disjointness within each layer and between cells now gives the
claimed uniqueness and both bounds on $y$.

Concatenate each path's lists in increasing cell order. The exit of
its step $j$ is $z_{a_{j+1}(i),j+1}$, the entrance of its next step
when there is one. Restoration gives $a_0(i)=a_N(i)=i$. The choices
of witnesses and lists are fixed independently of activation.

For a given activation set, let $u_j$ be the number of active
designations on step $j$ of this path. The active entries form a
sublist of the assigned list. A path using a prescribed transition
without a mark uses its empty sublist, and a stay without service
uses the stay bound. Joining the step walks and shortcutting
intermediate boundaries gives cost at most
\[
           \sum_{j=0}^{N-1}(4+u_j)\eta=(4N+t)\eta .
\]
Shared connections are charged separately on each traversal. When
$t=0$ the matching endpoints also permit using the original track
of the reference walk.
\end{proof}
\lean{\decl{LayerTape}{77}{Target.layer\_tape},
  \decl{Realize}{148}{Realize.realize},
  \decl{Service}{56}{Segments.steps\_price}}
\section{From local lists to a fixed tour}\label{sec:assembly}

We now prove \lemref{lem:batch}. The order of choices is important.
The partition and the cells are fixed before the reference sample.
If every good sample satisfies $\mathcal W$, then
$\Pr(\mathcal W)\ge1/2>\varepsilon$ by \eqref{eq:good-probability}
and \lemref{lem:scale}. In that case \lemref{lem:easy} suffices.
Otherwise fix a good sample outside $\mathcal W$. We may use the
entire array and all the deterministic conclusions of
\secref{sec:tracks} for this sample, together with the simultaneous
conclusion of \lemref{lem:occupancy}.

\subsection{The choice in each cell}

\begin{lemma}[Local service or few visits]\label{lem:local}
In every stable cell of a short region we can either construct a
layer as required in \lemref{lem:regionreset} with exactly $10Ng$
customers, or bound the total visit count by $N/100$ plus the visits
of labels in large classes.
\end{lemma}
\begin{proof}
In a long cell take the single list from \lemref{lem:long} and use
the identity permutation on all labels. The full service walk costs
at most $4\eta$ for its label and shortcutting gives the same bound
for every sublist. All other labels use empty lists and identity
steps. Even if the chosen label is in a large class, it is fixed
by this permutation.

In an ordinary cell choose one representative from each small class.
This is possible by taking the least label in each such class.
If the cell is poor, its actual lists satisfy the hypotheses of
\lemref{lem:occupancy} by \lemref{lem:tracks} and \eqref{eq:track-local}.
In particular they cover every sampled customer in the cell and
have no repeated customer. Hence at most $\floor{N/100}$ visits
belong to small classes. A padded cell outside the catalogue
$0\le h<n$ has no customers by construction, so the count bound
holds there as well.

If the cell is rich, take the routes of \lemref{lem:network-paths}
for all the selected classes. Extend their permutations by the
identity on the large classes. The lists have total size
$F^*\ge10Ng$, and their customers are distinct both within a class
and across classes by \lemref{lem:classes}(ii). Retain exactly $10Ng$
by scanning the lists in a fixed order and truncating once this
number has been reached. Keep the same permutation even if some
lists become empty. On a visiting label $i$, any $t$ retained
customers in route order give $t+1$ reachable pairs from $a_i$
to $b_{\pi(i)}$, each of cost at most $\eta$. Including the entrance
leg, this gives
\[
    d\bigl(z_{i,j},\text{chosen sublist},z_{\pi(i),j+1}\bigr)
          \le\tau+(t+1)\eta\le(4+t)\eta .
\]
Here and throughout, a sublist retains the original relative order.
Skipped labels and all labels in large classes have the empty
identity option of cost at most $\tau+\eta$. This supplies every
part of the required layer.
\end{proof}
\lean{\decl{LocalCase}{59}{Target.LocalCase.long\_layer},
  \decl{LocalCase}{111}{Target.LocalCase.poor\_count},
  \decl{WholeLayer}{132}{WholeLayer.layer},
  \decl{LocalCase}{155}{Target.local\_case}}

\subsection{Counting the recovered customers}

In a short region $a$ select the cells where we use the first option
of \lemref{lem:local}. Let $f_a$ count these selected cells, and let
$z_a$ count visits on large classes in all stable cells of the
region. For a discarded region set $f_a=z_a=0$. Write $l_a=v_a$
for a discarded region and $l_a=0$ otherwise. Then
\begin{equation}\label{eq:counts}
 v_a\le l_a+2Q^2(4N)+N^2/100+z_a+4N f_a,\qquad f_a\le N .
\end{equation}
Indeed, at most $2Q^2$ change cells cost at most $4N$ visits each.
The remaining unselected cells contribute at most $N/100$ each
apart from the visits already counted by $z_a$. The selected cells
each contribute at most $4N$. This estimate allows overcounting
of visits on large classes.

Apply \lemref{lem:regionreset} in each short region. In discarded
regions keep the endpoints and use empty lists. Let $y_a$ count
the resulting designations in region $a$. In both cases we obtain
\begin{equation}\label{eq:regional-reward}
 \frac{10Ng}{2} f_a-(2Q^2+1)QP_*(10Ng)
                  \le y_a\le 10Ng f_a .
\end{equation}
\lean{\decl{Pick}{57}{Target.pick\_layers},
  \decl{ServeRegion}{16}{Target.serve\_region}}

\begin{lemma}[Total recovery]\label{lem:recovery}
The total number of designations satisfies
$Mg/8\le\sum_a y_a\le20Mg$.
\end{lemma}
\begin{proof}
Using \eqref{eq:long-loss}, \eqref{eq:change-loss},
\eqref{eq:board-bound} and \lemref{lem:large-visits} in the sum of
\eqref{eq:counts} gives
\[
  4N\sum_a f_a
    \ge\left(\frac38-\frac1{6250}-\frac1{6250}
                       -\frac1{50}-\frac1{12}\right)M
    \ge \frac M4.
\]
Also $\sum_a f_a\le RN$, so $10Ng\sum_a f_a\le20Mg$.
By \lemref{lem:scale} and $RN^2\le2M$ the entire loss term in
\eqref{eq:regional-reward} satisfies
\[
 R(2Q^2+1)QP_*(10Ng)\le\frac{10RN^2g}{960}\le\frac{Mg}{48}.
\]
Consequently $\sum_a y_a\ge5Mg/16-Mg/48\ge Mg/8$, and the upper
bound follows directly from \eqref{eq:regional-reward}.
\end{proof}
\lean{\decl{RegionCount}{48}{Target.region\_count}}

\subsection{Service after activation}

Concatenate the fixed lists in lexicographic order of $(i,a)$,
first by run and then by region, exactly as for the endpoint pairs
in \secref{sec:tracks}. Call the resulting list $\ell$. Within a
region the assignment in \lemref{lem:regionreset} designates each
customer at most once. A customer cannot belong to two regions
because the cells form disjoint sets. Hence $\ell$ consists of
distinct elements of $S$ and $|\ell|=\sum_a y_a$.

Use as reference the depot walk through all recorded endpoint pairs,
of cost at most four. For the pair corresponding to $(i,a)$ let $t$
be the number of active designations on its list. When $t=0$ keep
the direct endpoint arc. This also handles all discarded regions
without any restriction on their track lengths. When $t\ge1$ use
the service walk from \lemref{lem:regionreset}. It has the same
endpoints and its cost is at most
\[
                   (4N+t)\eta\le5N\eta t .
\]
The walk between consecutive pairs is unchanged. Summing the
additional costs and deleting all auxiliary occurrences by
\lemref{lem:visits} proves the pointwise bound
\[
     d(o,\ell[A],o)\le4+5N\eta\,|\ell[A]|.
\]
Here $\ell[A]$ is the restriction of the fixed list to active
customers. Since each of its potential members has probability at
most $1/k$, \lemref{lem:recovery} and \eqref{eq:scales} give
\[
 C_o(\ell)\le4+5N\eta|\ell|/k
      \le4+100N\eta Mg/k=5.
\]
Together with $|\ell|\ge Mg/8$, this gives \eqref{eq:batchcost}
and completes the proof of \lemref{lem:batch}.
\lean{\decl{Combine}{42}{Target.combine},
  \decl{Combine}{92}{Target.light\_construction},
  \decl{Service}{80}{Segments.Plan.realized},
  \decl{Service}{125}{Segments.expected\_price},
  \decl{Geometry}{59}{Target.restored\_success}}
\lean{\decl{Extraction}{32}{Target.geometry\_at},
  \decl{Extraction}{54}{Target.batch\_at}}

\subsection{Passing to the two suprema}\label{sec:suprema}

\begin{proof}[Proof of \thmref{thm:main}]
The Lean definition uses finite lists of distinct natural-number
labels. This gives the same ratios as arbitrary finite vertex sets.
Indeed, enumerate any nonempty vertex set, encode a vertex by its
index, and decode indices outside the range as the first vertex.
Pull distance and probability back along the decoder. On the used
indices the two maps are inverse. Permutations, restrictions and
product weights thus correspond bijectively, preserving both costs
and the property of equal probabilities. Conversely a finite list
of distinct labels defines a finite vertex set by restriction.

For $n\ge2$ the two sets of ratios are nonempty, as seen from the
unit discrete metric with every customer certain. Both lie in
$[1,n]$ by \eqref{eq:sandwich}, and the equal-probability set is a
subset of the general one. This proves the middle inequality of
\eqref{eq:main}. The witness of \propref{pr:lower} gives the first
inequality by monotonicity of the cube on nonnegative numbers.

By \propref{prop:reduction} and the batch lemma, every ratio $x$
in the general set satisfies $Lx^3\le Cn$. To justify the passage
to the supremum, let $E$ be any nonempty bounded set of nonnegative
reals, $s=\sup E$, and $a\ge0$. We claim that $ax^d\le b$ for
all $x\in E$ implies $as^d\le b$ for each integer $d\ge0$.
For $d=0$ take any member. For the step from $d$ to $d+1$, use
\[
              ax^dy\le a\max(x,y)^{d+1}\le b\qquad(x,y\in E).
\]
At fixed $x$ replace $y$ by $s$, since $b/(ax^d)$ is an upper
bound when $ax^d>0$ and the zero case is immediate. Apply the
induction hypothesis with coefficient $as$. This proves the claim,
so $L\AG(n)^3\le Cn$ without assuming that a maximizing instance
exists.

Finally, for $n\ge2$ we have
$\ln n/(2\ln 2)\le L\le\ln n/\ln 2$ because $\floor{x}\ge x/2$
for $x\ge1$. Dividing \eqref{eq:main} by $L$ and taking cube roots
gives the two asserted asymptotic orders.
\end{proof}
\lean{\decl{Relabel}{185}{Relabel.ratios\_all},
  \decl{Relabel}{195}{Relabel.equal\_ratios\_all},
  \decl{Supremum}{104}{Supremum.pow\_sup},
  \decl{Supremum}{128}{Supremum.gap\_upper},
  \decl{Supremum}{147}{Supremum.gap\_compare},
  \decl{Extraction}{93}{finite\_bounds}}
\section{Scope of the formal verification}\label{sec:discussion}

\noindent
The Lean theorem \prooflink{Gap/Extraction.lean\#L93}{Gap.finite\_bounds}
proves \eqref{eq:main} with the constants and threshold of
\thmref{thm:main}. It uses \texttt{Nat.log 2 n} for $L$.
The declaration \prooflink{Gap/Extraction.lean\#L77}{Gap.adaptivity\_gap}
quantifies over positive constants and a threshold.
The per-instance upper bound
\prooflink{Gap/Extraction.lean\#L84}{Gap.upper\_all} applies to a
finite list of distinct vertices of any type with decidable equality.
The comparison of logarithms and the extraction of cube roots in
\secref{sec:suprema} complete the asymptotic argument.

\begin{table}[!ht]
\centering\small
\caption{Guide to the formal proof. File names link to \texttt{Gap/} at revision \fixedrevision.}
\label{tab:guide}
\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{.35\linewidth}
>{\ttfamily\raggedright\arraybackslash}X@{}}
\toprule
\S & Argument & \normalfont\small Main files\\
\midrule
2 & Grid and independent trials & \modulefile{Grid}, \modulefile{Lower}\\
3 & Depot, restriction and windows & \modulefile{Depot}, \modulefile{Far}, \modulefile{Heavy}, \modulefile{Windows}, \modulefile{WindowProduct}\\
4 & Budget for the probability bands & \modulefile{Cubic}, \modulefile{Round}, \modulefile{Budget}, \modulefile{Dyadic}, \modulefile{Bands}, \modulefile{Reduction}\\
5 & Scales and partition & \modulefile{RegularScale}, \modulefile{CutScale}, \modulefile{Partition}, \modulefile{Ordered}, \modulefile{Geometry}\\
6 & Runs, endpoints and large classes & \modulefile{Cells}, \modulefile{Runs}, \modulefile{Board}, \modulefile{Endpoints}, \modulefile{TrackRegion}, \modulefile{Tracks}, \modulefile{LargeClass}, \modulefile{ManyLarge}\\
7 & Ranks and uniform occupancy & \modulefile{Ranks}, \modulefile{RankBins}, \modulefile{RankGeometry}, \modulefile{Occupancy}, \modulefile{Encoding}, \modulefile{Good}\\
8 & Restoration and fixed assignments & \modulefile{Reset}, \modulefile{SparseReset}, \modulefile{Realize}, \modulefile{LayerTape}, \modulefile{Service}\\
9 & Assembly and final bounds & \modulefile{LocalCase}, \modulefile{Pick}, \modulefile{ServeRegion}, \modulefile{RegionCount}, \modulefile{Combine}, \modulefile{Relabel}, \modulefile{Supremum}, \modulefile{Extraction}\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{The remaining sizes.}
The separate theorem \prooflink{AllSizes.lean\#L66}{Review.all\_sizes}
extends \eqref{eq:main} to every $n\ge2$ with the same $c$ and $C$.
For $2\le n<16384$, we have $cn\le1\le L\AG_{\rm eq}(n)^3$.
For larger $n$, \propref{pr:lower} gives the lower bound.
For the upper bound, if $2\le n<400^3$, then $L\le n$ and
$\AG(n)\le n$ give $L\AG(n)^3\le n^4\le 400^9 n\le Cn$.
For $400^3\le n<2^{819200}$, the auxiliary estimate
$\AG(n)^3\le(2\cdot921636)^3 n$ from
\prooflink{Gap/Supremum.lean\#L189}{Gap.Supremum.gap\_cubic}
suffices because $L<819200$ and $819200(2\cdot921636)^3\le C$.
The remaining range follows from \thmref{thm:main}.

\paragraph{Reproducing the verification.}
The project uses Lean~4.19.0. The file
\prooflink{lake-manifest.json}{lake-manifest.json} pins mathlib to revision
\href{https://github.com/leanprover-community/mathlib4/tree/c44e0c8ee63ca166450922a373c7409c5d26b00b}{\texttt{c44e0c8}}.
Run \prooflink{verify.sh}{bash verify.sh} from the repository root.
The script builds the 70 modules of \texttt{Gap}, audits their axiom
dependencies, and replays proofs in the Lean kernel. The
\href{\proofblob/verification/windows-replay.log}{verification log}
records 3,272 audited declarations and 3,246 replayed declarations.
The audit found only \texttt{propext}, \texttt{Classical.choice},
and \texttt{Quot.sound}. The script also checks the 183 distinct
declaration names cited in the proof and separately checks
\prooflink{AllSizes.lean}{AllSizes.lean}.

\paragraph{Algorithmic scope.}
The upper bound establishes the existence of a fixed order for each
instance. Its proof uses optimal reference tours on auxiliary samples.
An efficient construction would need to account for the cost of finding
these tours or show how approximating them affects the bound.

\clearpage
\section*{AI assistance and provenance}
\phantomsection
\addcontentsline{toc}{section}{AI assistance and provenance}
\noindent
ChatGPT (OpenAI) proposed the main proof ideas. I used it to develop
the arguments and to draft and revise the manuscript. I reviewed the
proof outline and find the strategy sound, but I have not checked the
details myself.

The finite bounds in \thmref{thm:main} have been formally verified
in Lean~4. A separate Lean proof extends these bounds to all $n\ge 2$.
Some details of the construction and proof differ between the Lean
development and the exposition here.
\secref{sec:suprema} derives the asymptotic result from the verified
finite inequalities.

\medskip
\noindent\textsf{\textbf{Lean source}}\quad
\href{\proofrepo}{\nolinkurl{github.com/taozi7/directed-a-priori-tsp}}
\quad{\small(revision \fixedrevision)}

\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{9}
\raggedright
\setlength{\itemsep}{.7em}
\bibitem{BNPV}
J.~Blauth, M.~Neuwohner, L.~Puhlmann, and J.~Vygen.
Improved guarantees for the a priori TSP.
\emph{Mathematics of Operations Research} \textbf{50}(4), 2909--2940, 2025.
\newline\doi{10.1287/moor.2023.0322}.

\bibitem{CPT}
M.~Christalla, L.~Puhlmann, and V.~Traub.
Approximating asymmetric a priori TSP beyond the adaptivity gap.
In \emph{Proceedings of the 2026 Annual ACM--SIAM Symposium on Discrete
Algorithms}, 5374--5439, 2026.
\newline\doi{10.1137/1.9781611978971.194}.
\enspace\href{https://arxiv.org/abs/2510.17595}{arXiv:2510.17595}.

\bibitem{Jaillet}
P.~Jaillet.
A priori solution of a traveling salesman problem in which a random
subset of the customers are visited.
\emph{Operations Research} \textbf{36}(6), 929--936, 1988.
\newline\doi{10.1287/opre.36.6.929}.

\bibitem{ST}
D.~Shmoys and K.~Talwar.
A constant approximation algorithm for the a priori traveling salesman
problem. In \emph{Integer Programming and Combinatorial Optimization},
Lecture Notes in Computer Science \textbf{5035}, 331--343, 2008.
\newline\doi{10.1007/978-3-540-68891-4_23}.
\end{thebibliography}
\end{document}